\documentclass[11pt,a4paper]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\esssup}{\operatorname*{ess\,sup}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Leb}{\operatorname{Leb}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\cO}{\mathcal{O}}        % \cO_m: strict partial orders on {1,...,m}
\newcommand{\cG}{\mathcal{G}}        % good pairs (Section 3)
\newcommand{\Lw}{\mathrm{L}}         % \Lw_m(x,y): law of the order of m samples of the interval (x,y)
\newcommand{\Ch}{\mathrm{Ch}}        % chain law
\newcommand{\Sq}{\mathrm{Sq}}        % square law
\newcommand{\one}{\mathbf{1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\AxP}{\textup{(P)}}
\hypersetup{pdfauthor={Sai Vemprala},pdftitle={A self-similar order in the plane is a chain or flat two-dimensional spacetime}}

\title{A self-similar order in the plane is a chain\\ or flat two-dimensional spacetime}
\author{Sai Vemprala}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
A random order in the plane whose intervals all look alike is a chain or flat two-dimensional spacetime. Let $\pi$
be any probability measure on the plane whose two marginals have no atoms, and let $p<q$ mean that both coordinates
of $p$ are smaller. Suppose that the pairs $p<q$ whose rectangle has positive measure form a set of positive
measure, that for almost every one of them the order of $m$ random points of the rectangle has a law that does not
depend on the pair, for every $m$, and that two such points are comparable with positive probability.
Then this law is that of random points of a
line, or that of uniform random points of a causal diamond of the Minkowski plane. No density, smoothness or symmetry
is assumed, and $\pi$ may be singular. In the language of Bollob\'as and Brightwell, who asked in 1991 for a
classification of box-spaces: a finite-dimensional box-space that can be drawn in the plane has dimension $1$ or $2$
and the sample laws of the interval or of the square. We prove two further results in every dimension. Every space whose intervals all look
alike has a dimension $d\ge1$ and a clock: the best chains of $k$ steps have steps of volume exactly $k^{-d}$,
volume$^{1/d}$ obeys the reverse triangle inequality of proper time, $d=1$ only for a chain, and no interval splits
into two unrelated parts; if in addition its events are points, no interval can be cut into an earlier and a later
part unless it is a chain, and there is a unique model without twins. And if the order comes from a continuous field of cones with a continuous positive density and a
locality condition, then all its cones are copies of one homogeneous cone, and the law is that of this cone; this
step uses two theorems of a 2026 preprint of Vignali. Whether the same holds with no regularity assumed, when events are
points, is open, and so is whether $d$ is then always a whole number. AI systems found, wrote and refereed the proofs; no human expert has read
them.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection*{The question}

A causal diamond of Minkowski space has a property that is easy to state and hard to explain: every smaller diamond
inside it is a copy of the whole. Scatter points at random in the diamond and record only which point is in the past
of which. The random order so obtained has the same law whichever diamond one starts from. Bollob\'as and Brightwell
made this property into a definition \cite{BB}. A \emph{box-space} is a partially ordered measure space in which any
two intervals are isomorphic up to a scale factor. They proved that every box-space has a dimension, that volume to
the power one over the dimension behaves like proper time, and that long chains have a definite length; and they
asked which box-spaces exist:
\begin{quote}
``Ideally, one would like to classify all finite-dimensional reduced box-spaces. [\dots] the only examples we know of
are: the real interval $[0,1]$, the cone spaces [\dots], and other spaces that can be obtained from these by
repeatedly taking Cartesian products and performing $p$-expansions. It is difficult to believe that these are the only
ones [\dots]'' \cite[p.~65]{BB}
\end{quote}
The question matters outside combinatorics. In the causal set programme \cite{BLMS,BL} a spacetime is to be recovered
from a discrete set of events with nothing but their order, volume being the number of events. A classification of
box-spaces would say which continuum orders can arise at all, once one asks that no interval be distinguished from
any other, and it would say so without putting a manifold, a metric or a dimension in by hand.

In late 2026 two preprints took up the cone side of the question. Kaneko \cite{Kaneko} showed that the intervals of
every homogeneous convex cone are box-spaces, which adds Vinberg's cones \cite{Vinberg} to the list of examples.
Vignali \cite{Vignali} proved the converse for cones: among the orders given by a convex cone in $\R^n$, only the
homogeneous cones have intervals that all look alike. Both start from a cone in a vector space. Vignali notes that
his theorem says nothing about box-spaces that do not come from cones. This paper is about those: we start from an
order and a measure and ask what follows.

\subsection*{Results}

We work with a version of the box-space property that uses only the orders of finitely many random points
(Definition~\ref{def:selfsim}). An ordered probability space is \emph{self-similar} if for almost every pair $x<y$
the order induced by $m$ independent random points of the interval between $x$ and $y$ has a law $D_m$ that does not
depend on the pair, for every $m$. Every box-space of finite dimension is self-similar (Lemma~\ref{lem:boxself}).
The sequence $D=(D_m)$ is the \emph{law} of the space.

\medskip\noindent\textbf{The plane (Section~\ref{sec:plane}).}
Let $\pi$ be a Borel probability measure on $\R^2$ whose marginals have no atoms, with the order in which $p<q$ if
both coordinates of $p$ are strictly smaller. Theorem~\ref{thm:plane}: if $(\R^2,<,\pi)$ is self-similar, then its law
is the \emph{chain law} (the law of random points of a line) or the \emph{square law} (the law of uniform random points
of the unit square, which is the law of uniform random points of any causal diamond of the Minkowski plane). The
measure is arbitrary: it may be carried by a curve, by a fractal, or by a product of two Cantor sets, which is an
example with the square law. The proof does not use the group of similarities of the plane, which is not available
for a general measure. It goes through chains. The best chain of $n$ steps between two points has steps of volume
exactly $n^{-d}$ times the volume of the interval; such a chain divides the interval into $n^2$ cells; and in the
plane the measures of these cells are forced, up to reflection in the diagonal, by the volumes of the intervals
between points of the chain (Lemma~\ref{lem:cells}). In the limit the chain gives coordinates in which the symmetrised
measure is an explicit measure depending on $d$ only (Lemma~\ref{lem:coords}). If $d=1$ it sits on the diagonal, and
the law is the chain law. If $d>1$ it has a density, so the measure is absolutely continuous in these coordinates; and
an absolutely continuous measure that is self-similar has the square law, by an argument at a Lebesgue point of the
density (Lemma~\ref{lem:acsquare}). The square law has $d=2$, so no other value of $d$ occurs.

Corollary~\ref{cor:boxplanar} restates the theorem for box-spaces: a finite-dimensional box-space with a planar
representation has the sample laws of $[0,1]$ or of the square $[0,1]^2$, and its dimension in the sense of
\cite{BB} is $1$ or $2$ (Corollary~\ref{cor:bbdim} identifies that dimension with the number $d$ of this paper). In particular the minimal spaces of
Bollob\'as and Brightwell, which have every real dimension greater than $1$, cannot be drawn in the plane.

\medskip\noindent\textbf{Structure in general (Section~\ref{sec:structure}).}
For every self-similar space, with no further assumption, Theorem~\ref{thm:clock} gives a number $d\in[1,\infty)$
such that the best chains of $k$ steps in a typical interval have steps of normalised volume exactly $k^{-d}$; the
past and the future of a random point of an interval have volumes $a$ and $b$ with $a^{1/d}+b^{1/d}\le1$; the chain
constant lies in $[1,4]$; $d=1$ if and only if the law is the chain law; and a typical interval is directed and does
not split into two unrelated parts (Theorem~\ref{thm:directed}). Bollob\'as and Brightwell proved the statements on
chains for box-spaces; here they are proved from the laws of samples alone. We then add one axiom,
\emph{events are points} (Axiom~\AxP, Definition~\ref{def:axiomP}): two unrelated events are told apart by their
pasts and by their futures. The axiom excludes the $p$-expansions, in which an event has extent. Under it a typical
interval has no atoms and no class of twins of positive measure; it has a cut into an earlier and a later part only if the law is the chain law
(Theorem~\ref{thm:cut}); and there is a canonical model without twins, unique up to automorphism, onto which every
typical interval maps (Theorem~\ref{thm:model}).

\medskip\noindent\textbf{The smooth case (Section~\ref{sec:smooth}).}
Let $X$ be an open subset of $\R^n$ with a Borel strict partial order that is given to first order by a continuous
field of convex cones, with a continuous positive density, and with small intervals staying near their end points
(Definition~\ref{def:regular}). The chronological order of a strongly causal continuous cone field is an example, so
no metric is assumed, only cones. Theorem~\ref{thm:smooth}: if almost every interval has the same law, then all the
cones of the field are linear images of one homogeneous cone $K$, and the law is the law of $K$. The proof blows up
the space at a point and applies two theorems of Vignali \cite{Vignali}. Theorem~\ref{thm:smoothrough} replaces the
density by any measure with a non-zero absolutely continuous part; the conclusions then hold at the points of the
essential support of its density.

\subsection*{What is not proved}

We do not classify self-similar spaces. Section~\ref{sec:open} states the conjecture that, with Axiom~\AxP, the law of
a self-similar space is always the law of a homogeneous cone, names the four statements at which our attempt at a
proof stops, and lists the candidates for a counterexample that we tested numerically; none survived. Under Axiom~\AxP\ we do
not know whether the dimension $d$ is always an integer, except in the plane; without the axiom it is not, as the
minimal spaces show. In the plane, the theorem assumes that the events
are laid out in $\R^2$; we do not prove that an abstract self-similar space whose samples have order dimension at most
two has such a layout. The theorem for the plane is about laws of samples, and we do not prove that a reduced
box-space is determined by them. In the smooth case we do not know whether the locality condition can be dropped.
Nothing is proved about $\R^3$ with an arbitrary measure, and nothing in this paper singles out four dimensions.

\subsection*{Related work}

Box-spaces, their dimension, the reverse triangle inequality and the chain constant are due to Bollob\'as and
Brightwell \cite{BB}, as are the minimal spaces and the $p$-expansions that Axiom~\AxP\ excludes; samples of the minimal
space with uniform density are the random interval orders of \cite{JSW}, and interval orders are the orders without two disjoint
two-element chains \cite{Fishburn}. Random orders of uniform points of the square and of the cube were introduced by
Winkler \cite{Winkler}. The results on homogeneous cones that we use are those of Kaneko \cite{Kaneko} and Vignali
\cite{Vignali} described above; both are preprints that have not been refereed, and Theorems~\ref{thm:smooth}
and~\ref{thm:smoothrough} depend on two statements of \cite{Vignali}, which its author reports as checked in Lean.
The canonical model of Theorem~\ref{thm:model} rests on Janson's theory of poset limits \cite{Janson}. A measure on
the plane with non-atomic marginals is, after a change of coordinates, a permuton, and self-similarity is then a
statement about the copula of the measure: it is unchanged, as far as the order of samples can tell, under
restriction to almost every rectangle with corners in the support. The copulas invariant under truncation of one
variable were characterised in \cite{DJ}, and those invariant under truncation of both variables are the Clayton
family \cite{AJ,DJ}; in these papers the truncation is at thresholds, that is, by rectangles with one corner at a
corner of the square. We know these
results from abstracts only and do not use them. Our condition concerns almost every rectangle with corners in the support
and only the order of samples, and the classification here is by a different method. We searched the arXiv, Hexagon, Zenodo and GitHub
for the statement of Theorem~\ref{thm:plane} and for a classification of box-spaces in any dimension and found none;
the search was by title, abstract and keyword.

\subsection*{Organisation}

Section~\ref{sec:setting} gives the definitions, the relation to box-spaces and four lemmas on typical intervals.
Section~\ref{sec:structure} proves the results on dimension and clock and the consequences of Axiom~\AxP.
Section~\ref{sec:plane} proves the theorem in the plane, and Section~\ref{sec:smooth} the smooth case.
Section~\ref{sec:open} collects the open problems and the numerical tests. Section~\ref{sec:status} says how the
proofs were produced and checked.

% ---- begin sec-setting.tex ----
\section{Setting}\label{sec:setting}

\subsection{Ordered probability spaces and their sample laws}

\begin{definition}\label{def:ops}
An \emph{ordered probability space} is a probability space $(X,\mathcal F,\mu)$ with a strict partial order $<$ on $X$
whose graph $\{(x,y):x<y\}$ belongs to $\mathcal F\otimes\mathcal F$. For $x,y\in X$ the \emph{interval} is
$(x,y)=\{z\in X: x<z<y\}$ and its \emph{volume} is $V(x,y)=\mu((x,y))$. By Fubini's theorem every interval is
measurable and $V$ is a measurable function on $X\times X$.
\end{definition}

We write $\cO_m$ for the finite set of strict partial orders on the labels $\{1,\dots,m\}$. Points
$z_1,\dots,z_m$ of $X$ \emph{induce} the order in which $i$ is below $j$ if and only if $z_i<z_j$; equal points are
incomparable. For a pair $x<y$ with $V(x,y)>0$ let $\mu_{x,y}=\mu(\,\cdot\mid(x,y))$ be the normalised restriction
of $\mu$ to the interval, and let $\Lw_m(x,y)$ be the law, a probability vector indexed by $\cO_m$, of the order induced
by $m$ independent points with law $\mu_{x,y}$. For each $R\in\cO_m$ the number $V(x,y)^m\,\Lw_m(x,y)(R)$ is the
probability that $m$ independent points with law $\mu$ all fall in $(x,y)$ and induce $R$, so it is a measurable
function of $(x,y)$. The \emph{sample laws of the whole space} are the laws of the orders induced by $m$ independent
points with law $\mu$, $m\ge1$.

\begin{definition}\label{def:selfsim}
An ordered probability space $(X,<,\mu)$ is \emph{self-similar} if
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=3.2em]
\item\label{S1} the set of pairs $x<y$ with $V(x,y)>0$ has positive $\mu\times\mu$-measure;
\item\label{S2} there are probability vectors $D_m$ on $\cO_m$, $m\ge1$, such that $\Lw_m(x,y)=D_m$ for every $m$, for
$\mu\times\mu$-almost every pair $x<y$ with $V(x,y)>0$;
\item\label{S3} $D_2$ gives positive probability to the two orders in which the two labels are comparable.
\end{enumerate}
The sequence $D=(D_m)_{m\ge1}$ is the \emph{law} of the space.
\end{definition}

In words: almost every interval of positive volume looks the same, as far as the order of finitely many random points
can tell. Nothing is assumed about how two intervals are related as sets, and the whole space need not look like its
intervals. Each $D_m$ is invariant under permutations of the labels, and the restriction of $D_{m+1}$ to the labels
$1,\dots,m$ is $D_m$.

Two laws are central in this paper. The \emph{chain law} $\Ch=(\Ch_m)$: $\Ch_m$ is the uniform distribution on the
$m!$ linear orders of $\{1,\dots,m\}$. It is the law of $[0,1]$ with its usual order and Lebesgue measure. The
\emph{square law} $\Sq=(\Sq_m)$: $\Sq_m$ is the law of the order induced by $m$ independent uniform points of the
unit square $[0,1]^2$ with the product order, $(s,t)<(s',t')$ if and only if $s<s'$ and $t<t'$. This is the random
two-dimensional order of Winkler \cite{Winkler}. It is also flat two-dimensional spacetime: in the plane with
coordinates $(T,x)$ and the causal order $(T,x)\prec(T',x')$ if and only if $T'-T>|x'-x|$, the null coordinates
$s=T-x$, $t=T+x$ turn $\prec$ into the product order and every interval (a causal diamond) into a rectangle, so $m$
independent uniform points of any causal diamond of the Minkowski plane induce an order with law $\Sq_m$.

More generally, let $K\subset\R^n$ be a closed convex cone with non-empty interior that contains no line, and order
$\R^n$ by $x<_Ky$ if and only if $y-x\in\inter K$. If the group of linear maps preserving $K$ acts transitively on
$\inter K$, the cone is \emph{homogeneous}; then any two intervals are related by an affine map that preserves the
order and multiplies Lebesgue measure by a constant, so every interval, with normalised Lebesgue measure, is a
self-similar space, and all of them have one law, the \emph{law of $K$}. The chain law is the law of the half-line,
the square law is the law of the quadrant in $\R^2$, and the light cones $\{(T,x):T\ge|x|\}\subset\R^{n}$ are
homogeneous for every $n$. Kaneko \cite{Kaneko} showed that intervals of homogeneous cones have this property in the
stronger sense of the next subsection, and Vignali \cite{Vignali} proved the converse among cones: a cone all of whose
intervals have the same law is homogeneous.

\begin{definition}\label{def:axiomP}
A self-similar space with law $D$ satisfies \emph{Axiom~\AxP} (``events are points'') if, as $m\to\infty$, the
$D_m$-probability that the labels $1$ and $2$ are incomparable while every other label below $1$ is also below $2$
tends to $0$, and the same holds with ``above'' in place of ``below''.
\end{definition}

Axiom~\AxP\ is a property of the law $D$. It says that two incomparable points are almost surely told apart by their
pasts, each having something in its past that the other lacks, and likewise by their futures. It is used only in
Section~\ref{sec:structure}, and in Section~\ref{sec:smooth} as a conclusion.

\subsection{Box-spaces}\label{sec:boxspaces}

Self-similar spaces are a sample-law version of the \emph{box-spaces} of Bollob\'as and Brightwell \cite{BB}. In their
paper the interval between $x<y$ is the closed set $[x,y]=\{z:x\le z\le y\}$, and only those of positive measure are
called intervals. Two partially ordered measure spaces are \emph{scale-isomorphic} if there is an order-isomorphism
between them that multiplies the measure by a constant; a space is \emph{homogeneous} if any two of its intervals
are scale-isomorphic; and a \emph{box-space} is a homogeneous space of measure $1$ with at least one interval, a
unique minimal element $0$ and a unique maximal element $1$, so that $X=[0,1]$. They prove that every box-space has a
\emph{dimension} $d\in[1,\infty]$: the supremum over chains $0<x_1<\dots<x_{n-1}<1$ of the smallest of the $n$ measures
$\mu[x_i,x_{i+1}]$ (with $x_0=0$, $x_n=1$) equals $n^{-d}$
\cite[Theorem~1]{BB}, and for $x<y<z$
\[
\mu[x,z]^{1/d}\ \ge\ \mu[x,y]^{1/d}+\mu[y,z]^{1/d}
\]
\cite[Corollary~3]{BB}. Their examples are $[0,1]$, the cubes $[0,1]^d$ with the product order, the intervals of the
light cones, Cartesian products, and the \emph{$p$-expansions} \cite[Theorem~4]{BB}, which include the \emph{minimal
spaces}: the set of pairs $(x,y)$ with $0<x<y<1$, ordered by $(x,y)<(u,v)$ if and only if $y\le u$, with density
proportional to $(y-x)^{\alpha}$, $\alpha>-1$, of dimension $\alpha+2$ \cite[p.~63]{BB}. Random samples of the minimal
space with $\alpha=0$ are the random interval orders of Justicz, Scheinerman and Winkler \cite{JSW}. So the dimension
of a box-space can be any real number greater than $1$. Bollob\'as and Brightwell call a box-space \emph{reduced} if it has no proper quotient of the same kind
\cite[p.~64]{BB}, and they ask for a classification: ``Ideally, one would like to classify all finite-dimensional
reduced box-spaces'' \cite[p.~65]{BB}. Of their list of examples (the interval, the light cone spaces, and what
Cartesian products and $p$-expansions make of them) they write: ``It is difficult to believe that these are the only
ones''. The intervals of the homogeneous cones that are not light cones or products of them \cite{Kaneko,Vignali} are
examples not on that list.

In the minimal spaces the past of a point $(x,y)$ depends on $x$ alone, so two overlapping intervals are incomparable
points with nested pasts, and Axiom~\AxP\ fails. The same holds for every $p$-expansion.

\begin{lemma}\label{lem:boxself}
Let $X$ be a box-space of finite dimension in which the graph of $<$ is measurable, as is needed for the order of
random points to be a random variable. With the open intervals of Definition~\ref{def:ops}, $X$ is
self-similar in the sense of Definition~\ref{def:selfsim}, and its law $D$ consists of the sample laws of the whole
space.
\end{lemma}

\begin{proof}
Finite dimension means that the supremum above is positive for every $n$; for $n=3$ this gives points $0<x_1<x_2<1$
with $\mu[0,x_1]$, $\mu[x_1,x_2]$ and $\mu[x_2,1]$ positive. Points are measurable: for $x<y$ we have
$\{x\}=([x,y]\cap\{z:z<y\})\setminus(x,y)$ and $\{y\}=([x,y]\cap\{z:z>x\})\setminus(x,y)$. First, $\mu\{0\}=0$. Indeed, a scale-isomorphism from
$X$ onto an interval $[x,y]$ maps $0$ to $x$, so $\mu\{x\}=\mu\{0\}\,\mu[x,y]$ for every interval $[x,y]$. If
$\mu\{0\}>0$, apply this to $[0,x_2]$ and to $[0,1]$: $\mu[0,x_2]=1$, so $\mu([x_2,1]\setminus\{x_2\})=0$, that is,
$\mu[x_2,1]=\mu\{x_2\}=\mu\{0\}\,\mu[x_2,1]$, which forces $\mu\{0\}=1$ and contradicts $\mu[x_1,x_2]>0$. In the same
way $\mu\{1\}=0$. Hence the end points of every interval are null, $V(x,y)=\mu[x,y]$, and the normalised restriction
of $\mu$ to the open interval $(x,y)$ is the image of $\mu$ under the scale-isomorphism from $X$ onto $[x,y]$ whenever
$V(x,y)>0$. So \ref{S2} holds for every pair $x<y$ with $V(x,y)>0$, with $D_m$ the sample laws of the whole space.
Every pair $(x,y)$ with $0<x<x_1$ and $x_2<y<1$ has $x<y$ and $V(x,y)\ge V(x_1,x_2)>0$, and the set of these pairs
has measure $V(0,x_1)V(x_2,1)>0$; this gives \ref{S1}, and \ref{S3} because two independent points are then comparable
with positive probability.
\end{proof}

The converse is not claimed: Definition~\ref{def:selfsim} asks only for equal sample laws, and only for almost every
interval.

\subsection{Typical intervals}\label{sec:typical}

Throughout this subsection $(X,<,\mu)$ is a self-similar space with law $D$.

\begin{lemma}\label{lem:typical}
There is a measurable $\mu\times\mu$-null set $N\subset X\times X$ with the following properties. Call a pair $x<y$
\emph{typical} if $V(x,y)>0$ and $(x,y)\notin N$; its interval is then a \emph{typical interval}. Then almost every
pair $x<y$ with $V(x,y)>0$ is typical, and for every typical pair $(x,y)$:
\begin{enumerate}[label=\textup{(T\arabic*)},leftmargin=3.2em]
\item\label{T1} $\Lw_m(x,y)=D_m$ for every $m$;
\item\label{T2} for $\mu_{x,y}$-almost every $p$: the pair $(x,p)$ is typical or $V(x,p)=0$, and the pair $(p,y)$ is
typical or $V(p,y)=0$;
\item\label{T3} for $\mu_{x,y}\times\mu_{x,y}$-almost every $(p,q)$ with $p<q$: the pair $(p,q)$ is typical or
$V(p,q)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $N_0$ be the set of pairs $x<y$ with $V(x,y)>0$ and $\Lw_m(x,y)\ne D_m$ for some $m$. It is measurable, and null
by \ref{S2}. Given a measurable null set $N_k$, let $N_{k+1}$ be the union of $N_k$ and the set of pairs $x<y$ for
which $\mu\{p: x<p<y,\ (x,p)\in N_k\text{ or }(p,y)\in N_k\}>0$. This set is measurable by Fubini's theorem. It is
null: the set of triples $(x,y,p)$ with $(x,p)\in N_k$ is null for $\mu\times\mu\times\mu$, so its sections at almost
every $(x,y)$ are null, and the same holds for $(p,y)$. Put $N=\bigcup_kN_k$. Then $N$ is null, and \ref{T1} holds
because $N_0\subset N$. If $(x,y)\notin N$ then for every $k$ almost every $p\in(x,y)$ has $(x,p)\notin N_k$ and
$(p,y)\notin N_k$; the union over $k$ of the exceptional sets is null, which gives \ref{T2}. Finally
$\mu_{x,y}\times\mu_{x,y}$ has a bounded density with respect to $\mu\times\mu$, so $N$ is null for it, which is
\ref{T3}.
\end{proof}

For a typical pair $(x,y)$ we write $I=(x,y)$ and $\nu=\mu_{x,y}$. If $p<q$ are points of $I$, then by transitivity
the interval $(p,q)$ of $X$ lies in $I$, and $\nu$ conditioned on it is $\mu_{p,q}$. So $(I,<,\nu)$ is an ordered
probability space whose intervals are intervals of $X$, with the same laws $\Lw_m(p,q)$, and by \ref{T1} its
whole-space sample laws are $D_m$. For $z\in I$ put
\[
a(z)=\nu\{w\in I:w<z\}=\nu((x,z)),\qquad b(z)=\nu\{w\in I:w>z\}=\nu((z,y)),
\]
the normalised volumes of the past and of the future of $z$ in $I$. They satisfy $a+b\le1$.

\begin{lemma}[order statistics]\label{lem:orderstat}
Let $I$ be a typical interval and let $z_1,\dots,z_k$ be independent with law $\nu$. The joint law of the order
induced by $z_1,\dots,z_k$ and of the numbers $a(z_i)$, $b(z_i)$ and $\nu((z_i,z_j))$, $1\le i,j\le k$, depends only on
$D$ and not on the interval or the space.
\end{lemma}

\begin{proof}
Extend to an infinite sequence $z_1,z_2,\dots$ of independent points with law $\nu$. The order they induce on $\N$ is
a random order whose restriction to any $m$ labels has law $D_m$ by \ref{T1}; so its law is determined by $D$. By the
strong law of large numbers, almost surely $a(z_i)$ is the limit of the fraction of labels $l\le n$ with $z_l<z_i$,
and $b(z_i)$ and $\nu((z_i,z_j))$ are limits of the corresponding fractions. So all the quantities in the statement
are almost surely equal to measurable functions of the induced order on $\N$.
\end{proof}

\begin{lemma}[three-chains]\label{lem:threechain}
Let $I$ be a typical interval. Then $\nu\times\nu\times\nu\{(p,r,q):p<r<q\}>0$. Consequently $D_3$ gives positive
probability to the chain $1<2<3$, the set $\{z:a(z)>0,\ b(z)>0\}$ has positive $\nu$-measure, and $(I,<,\nu)$ is
itself a self-similar space with law $D$.
\end{lemma}

\begin{proof}
By \ref{T1} and \ref{S3}, two independent points of $I$ are comparable with positive probability, so the set $E$ of
points $q\in I$ with $a(q)>0$ has positive measure. For $q\in E$ the interval $(x,q)$ of $X$ has positive volume, and
by \ref{T2} it is typical for almost every $q\in E$; for such $q$ two independent points with law $\mu_{x,q}$ are
ordered, the first below the second, with probability $\tfrac12c$, where $c=D_2(\text{comparable})>0$. Conditionally on $q$, two further
independent points $p,r$ with law $\nu$ both fall in $(x,q)$ with probability $a(q)^2$, and are then independent with
law $\mu_{x,q}$. Hence
\[
\nu^{3}\{p<r<q\}=\int_E a(q)^2\,\tfrac12c\ \dd\nu(q)>0 .
\]
By \ref{T1} this probability is $D_3(1<2<3)$. It also equals $\int a(r)\,b(r)\,\dd\nu(r)$, so $a$ and $b$ are both
positive on a set of positive measure. Thirdly it equals $\int\!\!\int\one\{p<q\}\,\nu((p,q))\,\dd\nu(p)\,\dd\nu(q)$, so
the pairs $p<q$ of $I$ with $\nu((p,q))>0$ have positive measure, which is
\ref{S1} for $I$; \ref{S2} for $I$ with the same $D$ is \ref{T3}, and \ref{S3} concerns $D$ only.
\end{proof}

\begin{lemma}[transfer]\label{lem:transfer}
Let $(Y,<,\rho)$ be an ordered probability space whose whole-space sample laws are $D_m$, $m\ge1$, where $D$ is the
law of a self-similar space. Then $(Y,<,\rho)$ is self-similar with law $D$.
\end{lemma}

\begin{proof}
In any ordered probability space, with independent points $z_1,z_2$ drawn from its measure, define for
$R\in\cO_m$ the random variable
\[
\xi_R=\one\{z_1<z_2\}\;V(z_1,z_2)^m\;\Lw_m(z_1,z_2)(R)\in[0,1]
\]
(zero if $V(z_1,z_2)=0$): the conditional probability, given $z_1<z_2$, that $m$ further independent points all lie
in $(z_1,z_2)$ and induce $R$. For $R_1\in\cO_{m_1},\dots,R_r\in\cO_{m_r}$ the expectation of
$\xi_{R_1}\cdots\xi_{R_r}$ is the probability that, among $2+m_1+\dots+m_r$ independent points, the first is below the
second, all others lie between them, and the $i$th block of $m_i$ points induces $R_i$. This is the probability of a
set of orders, so it is determined by the whole-space sample laws. The variables are bounded, so their mixed moments
determine the joint law of every finite subfamily of $(\xi_R)_R$. Put $\eta_m=\sum_{R\in\cO_m}\xi_R
=\one\{z_1<z_2\}V(z_1,z_2)^m$.

Let $I$ be a typical interval of a self-similar space with law $D$, with its measure $\nu$. Its whole-space sample
laws are $D_m$. By \ref{T3}, almost surely $\xi_R=D_m(R)\,\eta_m$ for all $m$ and all $R\in\cO_m$, and by
Lemma~\ref{lem:threechain}, $\P(\eta_1>0)>0$. Both statements are properties of the joint laws of finitely many of
the variables $\xi_R$. These joint laws are the same in $(Y,<,\rho)$, because the whole-space sample laws are the
same. So in $Y$, for $\rho\times\rho$-almost every pair $z_1<z_2$ with $V(z_1,z_2)>0$ we have
$\Lw_m(z_1,z_2)(R)=D_m(R)$ for all $m$ and $R$, which is \ref{S2}; $\P(\eta_1>0)>0$ is \ref{S1}; and \ref{S3} concerns
$D$ only.
\end{proof}
% ---- end sec-setting.tex ----
% ---- begin sec-structure.tex ----
\section{Structure of self-similar spaces}\label{sec:structure}

In this section we collect what the definition of a self-similar space, together with Axiom~\AxP, implies without any
regularity assumption. Section~\ref{sec:clock} does not use Axiom~\AxP: it attaches to every law $D$ a dimension
$d\in[1,\infty)$ and shows that $V^{1/d}$ behaves like a clock. Section~\ref{sec:conseqP} uses Axiom~\AxP\ and contains
the absence of cuts and the canonical model. We keep the notation of Section~\ref{sec:typical}. In a typical interval
$I=(x,y)$ with normalised measure $\nu$ we write
\[
\operatorname{past}(z)=\{w\in I:w<z\}=(x,z),\qquad \operatorname{fut}(z)=\{w\in I:w>z\}=(z,y),
\]
so that $a(z)=\nu(\operatorname{past}(z))$ and $b(z)=\nu(\operatorname{fut}(z))$.

\subsection{Dimension and clock}\label{sec:clock}

For an order $R$ on $\{1,\dots,m\}$ let $0+R$ be the order on $\{0,\dots,m\}$ that extends $R$ and has $0$ below
everything, and let $R+0$ be the one that has $0$ above everything. We write
\[
\kappa_s=D_s(1<2<\dots<s)\quad(s\ge1),\qquad \kappa_0=1,
\]
for the chain probabilities, so $\kappa_0=\kappa_1=1$. Expectations $\E$ refer to a point $z$ with law $\nu$ in a
typical interval, and $0^0=1$.

\begin{lemma}[two-sided factorisation]\label{lem:factor}
Let $D$ be the law of a self-similar space. For every $m\ge1$ and every $R\in\cO_m$,
\[
D_{m+1}(0+R)=\E[b^m]\,D_m(R),\qquad D_{m+1}(R+0)=\E[a^m]\,D_m(R).
\]
The chain probabilities satisfy $\kappa_{s+1}=\E[b^s]\,\kappa_s=\E[a^s]\,\kappa_s$ for $s\ge1$. They are all positive
and non-increasing in $s$, and $a(z)$ and $b(z)$ have the same distribution under $\nu$. Moreover
\begin{equation}\label{eq:mixedmoments}
\E[a^ib^j]=\frac{\kappa_{i+j+1}}{\kappa_i\,\kappa_j}\qquad\text{for all }i,j\ge0,
\end{equation}
so the joint law of $(a,b)$ is determined by the numbers $\kappa_s$.
\end{lemma}

\begin{proof}
Condition on the point $z_0$ with label $0$. The other $m$ points all lie above it with probability $b(z_0)^m$, and if
$b(z_0)>0$ they are then independent points of the normalised future of $z_0$, which is a typical interval for almost
every $z_0$ with $b(z_0)>0$ by \ref{T2}. So they induce $R$ with conditional probability $D_m(R)$. Points $z_0$ with
$b(z_0)=0$ contribute nothing to either side. This is the first identity, and the second is proved in the same way with
pasts. Taking for $R$ a chain gives the two formulas for $\kappa_{s+1}$. By Lemma~\ref{lem:threechain} the functions $a$
and $b$ are both positive on a set of positive measure, so $\E[a^s]>0$ and $\E[b^s]>0$. As $\kappa_1=1$, all $\kappa_s$
are positive, and they are non-increasing because $b\le1$. It follows that $\E[a^s]=\E[b^s]$ for all $s\ge1$. A
distribution on $[0,1]$ is determined by its moments, so $a$ and $b$ have the same distribution.

For \eqref{eq:mixedmoments} consider $i+j+1$ independent points $x_1,\dots,x_i,z,y_1,\dots,y_j$ with law $\nu$. The
probability that $x_1<\dots<x_i<z<y_1<\dots<y_j$ is $\kappa_{i+j+1}$. Conditioning on $z$, it is also
\[
\int a(z)^i\,\Lw_i(x,z)(1<\dots<i)\;b(z)^j\,\Lw_j(z,y)(1<\dots<j)\;\dd\nu(z),
\]
where a factor with $i=0$ or $j=0$ is read as $1$ and the integrand is read as $0$ where $a(z)=0$ and $i\ge1$, or
$b(z)=0$ and $j\ge1$. By \ref{T2} the two chain probabilities in the integrand are $\kappa_i$ and $\kappa_j$ for almost
every $z$ for which the intervals concerned have positive volume. So the integral is $\kappa_i\kappa_j\E[a^ib^j]$, which
is \eqref{eq:mixedmoments}. The pair $(a,b)$ takes values in $[0,1]^2$, so its joint law is determined by its mixed
moments.
\end{proof}

This is the abstract form of the factorisation found by Kaneko \cite{Kaneko} and of \cite[Theorem~1.3]{Vignali}. In a
self-similar space it holds automatically, on both sides and for every $m$.

Let $I=(x,y)$ be a typical interval and $k\ge1$. A \emph{$k$-chain} of $I$ is a sequence $(z_1,\dots,z_{k-1})\in I^{k-1}$
with $x<z_1<\dots<z_{k-1}<y$. With $z_0=x$ and $z_k=y$, its \emph{pieces} are the $k$ intervals $(z_i,z_{i+1})$,
$0\le i\le k-1$, and the mass of a piece is its $\nu$-measure. Let $g(k)$ be the supremum of the numbers $c\ge0$ such that
the set of $k$-chains all of whose pieces have mass at least $c$ has positive $\nu^{k-1}$-measure. For $c=0$ this set has
measure $\kappa_{k-1}>0$, so $g(k)$ is well defined, and $g(1)=1$. By Lemma~\ref{lem:orderstat}, $g(k)$ depends only on
$D$.

\begin{theorem}[dimension and clock]\label{thm:clock}
Let $D$ be the law of a self-similar space. Axiom~\AxP\ is not assumed. In every typical interval the following hold.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
\item\label{C1} $g(k)\le1/k$, $g$ is non-increasing, and $g(2)=\esssup\min(a,b)>0$.
\item\label{C2} $g(kl)=g(k)\,g(l)$ for all $k,l\ge1$.
\item\label{C3} There is $d\in[1,\infty)$ with $g(k)=k^{-d}$ for all $k\ge1$. By \ref{C1} this number is
\[
d=-\log_2\esssup\min(a,b).
\]
\item\label{C4} $a(z)^{1/d}+b(z)^{1/d}\le1$ for almost every $z$. Equivalently, for every typical pair $(x,y)$ and almost
every $z\in(x,y)$,
\[
V(x,z)^{1/d}+V(z,y)^{1/d}\le V(x,y)^{1/d}.
\]
The number $d$ is the largest exponent with this property.
\item\label{C5} For every $t\in(0,1)$ and $\varepsilon>0$,
$\nu\{a^{1/d}>t-\varepsilon,\ b^{1/d}>1-t-\varepsilon\}>0$. Hence
\[
\esssup\{b:a\ge U\}=(1-U^{1/d})^d\qquad\text{for }0\le U<1,
\]
where the left side is the essential supremum of $b$ on the set $\{a\ge U\}$.
\item\label{C6} The numbers $c_s=s\,\kappa_s^{1/(ds)}$ converge to a constant $c_D\in[1,4]$, the \emph{chain constant}
of $D$, and $c_D=\sup_sc_s$.
\item\label{C7} $d=1$ if and only if $D$ is the chain law.
\end{enumerate}
\end{theorem}

We call $d$ the \emph{dimension} of $D$. For box-spaces, \ref{C1} to \ref{C6} are results of Bollob\'as and Brightwell
\cite[Theorems~1, 2, 7, Corollary~3]{BB}. Their suprema are over points and their intervals are related by exact
scale-isomorphisms. Here only the sample laws of almost every interval are known to agree, so the suprema are essential
suprema and the statements hold almost everywhere.

\begin{proof}
\ref{C1} The $k$ pieces of a $k$-chain are pairwise disjoint, so the smallest has mass at most $1/k$. Deleting $z_k$ from
a $(k+1)$-chain $(z_1,\dots,z_k)$ gives a $k$-chain whose last piece contains the last two pieces of the old one. So if the
$(k+1)$-chains with all pieces of mass at least $c$ have positive measure, then by Fubini's theorem so do the $k$-chains
with all pieces of mass at least $c$. Hence $g(k+1)\le g(k)$. For $k=2$ the chain is one point $z$ with pieces of mass
$a(z)$ and $b(z)$, so $g(2)=\esssup\min(a,b)$, and this is positive by Lemma~\ref{lem:threechain}.

\medskip\noindent\ref{C2} We first show $g(kl)\ge g(k)g(l)$. We may assume that the right side is positive. Let
$0<c<g(k)$ and $0<c'<g(l)$, and let $S$ be the set of $k$-chains with all pieces of mass at least $c$. For almost every
chain in $S$ all $k$ pieces are typical intervals, by \ref{T2} and \ref{T3}, because their masses are positive. In each
piece the set of $l$-chains all of whose pieces have mass at least $c'$ times the mass of the piece has positive measure,
since $g(l)$ is the same for every typical interval. By Tonelli's theorem the concatenations form a set of $kl$-chains of
positive measure with all pieces of mass at least $cc'$. So $g(kl)\ge cc'$.

Now we show $g(kl)\le g(k)g(l)$. We may assume $g(kl)>0$. Let $0<c<g(kl)$ and let $S$ be the set of $kl$-chains with all
pieces of mass at least $c$, which has positive measure. The law of the coarse chain $(z_l,z_{2l},\dots,z_{(k-1)l})$ under
$\nu^{kl-1}$ restricted to $S$ is absolutely continuous with respect to $\nu^{k-1}$. By the definition of $g(k)$ the set of
$k$-chains with all pieces of mass greater than $g(k)$ is null, so for almost every chain in $S$ the coarse chain has a
piece of mass at most $g(k)$. Fix $j$ such that this happens for the piece $(z_{jl},z_{(j+1)l})$ on a subset $S_j$ of $S$
of positive measure. By Tonelli's theorem there is a chain in $S_j$ for which the piece $J=(z_{jl},z_{(j+1)l})$ is typical,
has mass $m\le g(k)$, and is such that the set of $l$-chains of $J$ that complete the remaining points of the chain to an
element of $S_j$ has positive measure. The pieces of these $l$-chains have mass at least $c=(c/m)\,m$. So $c/m\le g(l)$,
and $c\le g(k)g(l)$.

\medskip\noindent\ref{C3} For $k\ge2$ and $2^j\ge k$ we have $g(k)\ge g(2^j)=g(2)^j>0$ by \ref{C1} and \ref{C2}. So we can
write $g(k)=k^{-d_k}$ with $d_k<\infty$, and $d_k\ge1$ by \ref{C1}. Let $k,n\ge2$ and $t\ge1$, and choose $s$ with
$k^s\le n^t<k^{s+1}$. By \ref{C1} and \ref{C2}, $g(k)^s\ge g(n)^t\ge g(k)^{s+1}$, that is,
\[
s\,d_k\log k\le t\,d_n\log n\le(s+1)\,d_k\log k,\qquad\text{while}\qquad s\log k\le t\log n<(s+1)\log k .
\]
So $s/(s+1)\le d_n/d_k\le(s+1)/s$. As $t\to\infty$ also $s\to\infty$, and $d_n=d_k$. The explicit formula is the case
$k=2$.

\medskip\noindent\ref{C4} Suppose $a^{1/d}+b^{1/d}>1$ on a set of positive measure. On this set $a$ and $b$ are positive,
because $a,b\le1$. Hence there are numbers $a_0,b_0>0$ with $a_0^{1/d}+b_0^{1/d}>1$ such that $\{a\ge a_0,\ b\ge b_0\}$ has
positive measure, since countably many rational choices of $(a_0,b_0)$ suffice. Since $a+b\le1$ we have $a_0+b_0\le1$, so
both numbers are less than $1$. Let $s_0$ be the solution of $a_0^{s}+b_0^{s}=1$. The left side is decreasing in $s$, so
$s_0>1/d$.

Fix $\tau\in(0,1)$. Consider the binary tree in which the root has weight $1$, a node of weight $w>\tau$ has two children
of weights $wa_0$ and $wb_0$, and the nodes of weight at most $\tau$ are leaves. With $m=\min(a_0,b_0)$, every leaf has
weight in $(\tau m,\tau]$. The sum of $w^{s_0}$ over the leaves is $1$, so the number $k$ of leaves is at least
$\tau^{-s_0}$. We realise the tree in $I$. By Lemma~\ref{lem:orderstat}, every typical interval $J$ has a set of positive
measure of points $z$ whose past and future in $J$ have normalised volumes at least $a_0$ and $b_0$, and for almost all
of them both sub-intervals are typical by \ref{T2}. Splitting recursively along the tree gives, by Tonelli's theorem, a set
of $k$-chains of positive measure whose pieces have masses at least the corresponding leaf weights, hence greater than
$\tau m$. So
\[
\tau m\le g(k)=k^{-d}\le\tau^{s_0d},\qquad\text{that is,}\qquad m\le\tau^{s_0d-1},
\]
for every $\tau\in(0,1)$. As $s_0d>1$, letting $\tau\to0$ gives $m\le0$, a contradiction.

The second form follows by multiplying with $V(x,y)^{1/d}$, since $V(x,z)=a(z)V(x,y)$ and $V(z,y)=b(z)V(x,y)$. For the
maximality of $d$ let $d'>d$. By \ref{C3} the set $\{\min(a,b)\ge2^{-d}-\varepsilon\}$ has positive measure for every
$\varepsilon>0$, and on it $a^{1/d'}+b^{1/d'}\ge2(2^{-d}-\varepsilon)^{1/d'}$, which is greater than $1$ for small
$\varepsilon$.

\medskip\noindent\ref{C5} Let $n\ge2$, $0<j<n$ and $0<c<n^{-d}$. By \ref{C3}, on a set of $n$-chains of positive measure
all pieces have mass at least $c$. By \ref{T2}, \ref{T3} and Fubini's theorem, for almost every such chain the inequality
of \ref{C4} holds for all the triples $(x,z_i,z_{i+1})$ and $(z_i,z_{i+1},y)$. By induction
$a(z_j)^{1/d}\ge j\,c^{1/d}$ and $b(z_j)^{1/d}\ge(n-j)\,c^{1/d}$. By Fubini's theorem the set of points $z_j$ with these
two properties has positive measure. Letting $c\to n^{-d}$ and approximating $t$ by $j/n$ gives the first claim. In the
formula for the essential supremum, the inequality ``$\le$'' is \ref{C4}. For ``$\ge$'' choose $j/n<1$ slightly above
$U^{1/d}$ and $c$ so close to $n^{-d}$ that $j^dc\ge U$. Then $a\ge U$ and $b\ge(n-j)^dc$ on a set of positive measure, and
$(n-j)^dc$ is as close to $(1-U^{1/d})^d$ as we like.

\medskip\noindent\ref{C6} \emph{An upper bound for $\kappa_{2s+1}$.} By \eqref{eq:mixedmoments} with $i=j=s$ (condition on
the middle point of a chain of $2s+1$ points), $\kappa_{2s+1}=\E[a^sb^s]\,\kappa_s^2$. By \ref{C4} and the inequality
between the arithmetic and the geometric mean, $(ab)^{1/d}\le1/4$, so $ab\le4^{-d}$ almost everywhere. Hence
\begin{equation}\label{eq:chainupper}
\kappa_{2s+1}\le4^{-ds}\,\kappa_s^2 .
\end{equation}

\emph{Monotonicity along multiples.} Let $k,s\ge1$ and $0<c<k^{-d}$. By \ref{C3}, \ref{T2} and \ref{T3} there is a
$k$-chain whose pieces are typical and have mass at least $c$. Consider $ks$ independent points with law $\nu$. With
probability at least $(c^s\kappa_s)^k$ the first $s$ of them lie in the first piece and form a chain in the order of their
labels, the next $s$ lie in the second piece and form a chain in the order of their labels, and so on. Every point of a
piece is below every point of the next piece, so then all $ks$ points form a chain in the order of their labels. Hence
$\kappa_{ks}\ge c^{ks}\kappa_s^k$, and letting $c\to k^{-d}$ we get $\kappa_{ks}\ge k^{-dks}\kappa_s^k$. Therefore
\[
c_{ks}=ks\,\kappa_{ks}^{1/(dks)}\ge ks\cdot k^{-1}\,\kappa_s^{1/(ds)}=c_s .
\]
With $s=1$ this gives $c_k\ge c_1=1$ for every $k$.

\emph{Convergence.} Fix $s$, let $k\ge1$, $ks\le n\le N$ with $N=(k+1)s$. By Lemma~\ref{lem:factor},
$\kappa_n\ge\kappa_N=(c_N/N)^{dN}$. We have $c_s\le c_N\le N$, because $\kappa_N\le1$, and $N/n\le1+1/k$. Hence
\[
c_n\ge n\Bigl(\frac{c_N}{N}\Bigr)^{N/n}\ge n\Bigl(\frac{c_s}{N}\Bigr)^{1+1/k}
\ge\frac{k}{k+1}\,c_s\Bigl(\frac{c_s}{N}\Bigr)^{1/k}.
\]
For fixed $s$ the right side tends to $c_s$ as $k\to\infty$, because $((k+1)s)^{1/k}\to1$. So
$\liminf_nc_n\ge c_s$ for every $s$, and $\lim_nc_n$ exists in $[1,\infty]$ and equals $\sup_sc_s$.

\emph{The bound $4$.} Let $s_j=2^j-1$, so $s_1=1$ and $s_{j+1}=2s_j+1$. We claim
\[
-\log_2\kappa_{s_j}\ge d\,\bigl(2^j(j-2)+2\bigr)\qquad(j\ge1).
\]
For $j=1$ both sides are $0$. If the claim holds for $j$, then by \eqref{eq:chainupper}
\begin{align*}
-\log_2\kappa_{s_{j+1}}&\ge2d(2^j-1)-2\log_2\kappa_{s_j}\\
&\ge d\,\bigl(2^{j+1}-2+2^{j+1}(j-2)+4\bigr)=d\,\bigl(2^{j+1}(j-1)+2\bigr),
\end{align*}
which is the claim for $j+1$. Since $2^j(j-2)+2=(2^j-1)(j-2)+j$, it follows that
\[
c_{s_j}=s_j\,\kappa_{s_j}^{1/(ds_j)}\le(2^j-1)\,2^{-(j-2)}\,2^{-j/(2^j-1)}<4 .
\]
The sequence $(c_{s_j})_j$ has the same limit as $(c_n)_n$, so the limit lies in $[1,4]$.

\medskip\noindent\ref{C7} The chain law is the law of $[0,1]$ with Lebesgue measure, where $g(k)=1/k$, so $d=1$.
Conversely let $d=1$ and $\varepsilon\in(0,1)$. Since $g(2)=1/2$, there is a point $z$ with typical pieces $J_0=(x,z)$ and
$J_1=(z,y)$ of mass at least $(1-\varepsilon)/2$ each, and hence at most $(1+\varepsilon)/2$ each. Two independent points
are comparable if they fall in different pieces. If they fall in the same piece they are incomparable with conditional
probability $q=1-D_2(\text{comparable})$. At least one of them falls outside $J_0\cup J_1$ with probability at most
$2\varepsilon$, and they fall in the same piece with probability at most $(1+\varepsilon)/2$. So
\[
q\le2\varepsilon+q\,\frac{1+\varepsilon}{2}.
\]
Letting $\varepsilon\to0$ gives $q\le q/2$, so $q=0$. Then every $D_m$ is carried by linear orders and, being invariant
under permutations of the labels, it is the uniform distribution on them. So $D$ is the chain law.
\end{proof}

\begin{corollary}[the dimension of a box-space]\label{cor:bbdim}
Let $X$ be a box-space of finite dimension in which the graph of $<$ is measurable, and let $D$ be its law
\textup{(}Lemma~\ref{lem:boxself}\textup{)}. Then the number $d$ of Theorem~\ref{thm:clock} is the dimension of $X$ in
the sense of \cite{BB}.
\end{corollary}

\begin{proof}
Let $d'$ be the dimension of \cite{BB}, so that the supremum $V_n$ over chains $0<x_1<\dots<x_{n-1}<1$ of the smallest of
the measures $\mu[x_i,x_{i+1}]$ is $n^{-d'}$. By the proof of Lemma~\ref{lem:boxself}, end points of intervals are null,
every pair $x<y$ with $V(x,y)>0$ has the law $D$, and $\kappa_s$ is the probability that $s$ independent points of $X$
form a chain in the order of their labels.

Let $0<c<g(n)=n^{-d}$. A typical interval $(x,y)$ has an $n$-chain all of whose pieces have $\nu$-mass at least $c$. Its
preimage under the scale-isomorphism from $X$ onto $[x,y]$ is a chain $0<x_1<\dots<x_{n-1}<1$ with
$\mu[x_i,x_{i+1}]\ge c$. So $V_n\ge n^{-d}$, that is, $d'\le d$.

Conversely let $s\ge1$ and $0<c<V_s$, and take a chain $0=x_0<x_1<\dots<x_s=1$ with $\mu[x_{i-1},x_i]\ge c$ for all $i$.
With probability at least $c^s$ the $i$th of $s$ independent points falls in the open interval $(x_{i-1},x_i)$ for every
$i$, and then the points form a chain in the order of their labels. Hence $\kappa_s\ge V_s^{\,s}=s^{-d's}$. By
Theorem~\ref{thm:clock}\ref{C6}, $s\,\kappa_s^{1/(ds)}=c_s\le4$, so $\kappa_s\le(4/s)^{ds}$. Therefore
$s^{d-d'}\le4^d$ for every $s$, and $d\le d'$.
\end{proof}

\begin{remark}\label{rem:clock}
(a) The function $\tau(x,y)=V(x,y)^{1/d}$ is a clock built from order and measure alone. It satisfies the reverse triangle
inequality almost everywhere, and by Theorem~\ref{thm:clock}\ref{C5} equality is approached at every ratio $t:1-t$. For a
cone in $\R^n$ we have $d=n$, and the inequality is \cite[Lemma~2.1]{Vignali}, a form of the Brunn--Minkowski inequality.

(b) There is no infinite-dimensional self-similar space: $d<\infty$ follows from the conditions \ref{S1} to \ref{S3}
through Lemma~\ref{lem:threechain}.

(c) The dimension is an invariant of the law $D$. For the law of a homogeneous cone it is the dimension $n$ of the cone.
\end{remark}

\begin{question}\label{q:integer}
Let $D$ be the law of a self-similar space that satisfies Axiom~\AxP. Is its dimension $d$ an integer?
\end{question}

If every such law is the law of a homogeneous cone, the answer is yes, by Remark~\ref{rem:clock}(c). So a space with
Axiom~\AxP\ and non-integer $d$ would show that there are other laws, and a proof that $d$ is an integer would be a
quantitative use of Axiom~\AxP. Without the axiom the answer is no. Every real $d\ge1$ is the dimension of a box-space,
by the minimal spaces and the $p$-expansions of Section~\ref{sec:boxspaces}, but those spaces violate Axiom~\AxP. In the
direction of the question, Theorem~\ref{thm:clock}\ref{C7} settles only the value $d=1$.

\subsection{Consequences of Axiom \texorpdfstring{\AxP}{(P)}}\label{sec:conseqP}

We begin with a few examples. The interval $[0,1]$ is self-similar with the chain law and satisfies Axiom~\AxP. An
antichain is not self-similar, because it violates \ref{S1}. A self-similar space with an atom inside an interval of
positive volume, for a set of such intervals of positive measure, violates Axiom~\AxP, by Lemma~\ref{lem:noatoms} below. If
$X$ is self-similar, then so is the pull-back $X\times[0,1]$, with the product measure and the order $(x,s)<(y,t)$ if and
only if $x<y$, and it has the same law. Finally, \ref{S2} restricts only pairs with $V>0$. So a self-similar space may
contain arbitrary further parts whose comparable pairs all have null intervals, for example a disjoint antichain, and the
law $D$ does not see them.

\begin{lemma}[integral form of Axiom~\AxP]\label{lem:IVstar}
Let $D$ be the law of a self-similar space and let $I$ be a typical interval with measure $\nu$. Then $D$ satisfies
Axiom~\AxP\ if and only if
\begin{equation}\label{eq:IVstar}
\begin{aligned}
\nu\times\nu\{(p,q):p,q\text{ incomparable},\ \nu(\operatorname{past}(p)\setminus\operatorname{past}(q))=0\}&=0,\\
\nu\times\nu\{(p,q):p,q\text{ incomparable},\ \nu(\operatorname{fut}(p)\setminus\operatorname{fut}(q))=0\}&=0,
\end{aligned}
\end{equation}
where ``incomparable'' includes the case $p=q$.
\end{lemma}

\begin{proof}
By \ref{T1} the first probability in Definition~\ref{def:axiomP} is the integral of
\[
\bigl(1-\nu(\operatorname{past}(p)\setminus\operatorname{past}(q))\bigr)^{m-2}
\]
over the incomparable pairs $(p,q)$ with respect to $\nu\times\nu$. As $m\to\infty$ it decreases to the measure of the
first set in \eqref{eq:IVstar}. The second probability is treated in the same way, with futures.
\end{proof}

In the rest of this subsection, unless we say otherwise, $(X,<,\mu)$ is a self-similar space with law $D$ that satisfies
Axiom~\AxP, and $I=(x,y)$ is a typical interval with measure $\nu$. By Lemma~\ref{lem:threechain}, $I$ is then itself a
self-similar space with law $D$ that satisfies Axiom~\AxP.

\begin{lemma}[no atoms]\label{lem:noatoms}
The measure $\nu$ has no atoms, and two independent points with law $\nu$ are almost surely distinct.
\end{lemma}

\begin{proof}
The event $p=q$ is contained in the first set of \eqref{eq:IVstar}, which is null; this gives the second claim. For the first
claim, suppose that $A$ is an atom, that is, a measurable set of positive measure every measurable subset of which has
measure $0$ or $\nu(A)$. The graph of $<$ on $I$ belongs to $\mathcal F_0\otimes\mathcal F_0$ for some countably generated
$\sigma$-field $\mathcal F_0$ of measurable sets. Let $E_1,E_2,\dots$ generate $\mathcal F_0$ and let $C$ be the
intersection over $n$ of whichever of $E_n$, $I\setminus E_n$ contains $A$ up to a null set. Then $\nu(C)\ge\nu(A)>0$, and
every set in $\mathcal F_0$ contains $C$ or is disjoint from $C$. All sets $\operatorname{past}(w)$ and $\operatorname{fut}(w)$ belong to
$\mathcal F_0$. Let $p,q\in C$. If $p<q$, then $\operatorname{past}(q)$ contains $p$, hence $C$, hence $q$, which is impossible. So $p$
and $q$ are incomparable. For $w\in I$ we have $w<p$ if and only if $C\subset\operatorname{fut}(w)$, if and only if $w<q$, so
$\operatorname{past}(p)=\operatorname{past}(q)$. Thus $C\times C$ lies in the first set of \eqref{eq:IVstar}, which contradicts $\nu(C)>0$.
\end{proof}

\begin{lemma}[pasts and futures]\label{lem:pastfuture}
For almost every $z\in I$ we have $a(z)>0$ and $b(z)>0$. Hence for almost every $z\in I$ the intervals $(x,z)$ and
$(z,y)$ are typical.
\end{lemma}

\begin{proof}
Let $E=\{z:a(z)=0\}$. For every $q\in E$ the set $\{p:p<q\}$ is null, so
$\nu\times\nu\{(p,q)\in E\times E:p<q\}=0$, and by symmetry almost every pair in $E\times E$ is incomparable. For
$p,q\in E$ we have $\nu(\operatorname{past}(p)\setminus\operatorname{past}(q))\le a(p)=0$. So $E\times E$ lies, up to a null set, in the first set of
\eqref{eq:IVstar}, and $\nu(E)=0$. The second half of \eqref{eq:IVstar} gives $b>0$ almost everywhere in the same way. The
last claim is \ref{T2}.
\end{proof}

Call two points $p,q\in I$ \emph{twins} if $\operatorname{past}(p)=\operatorname{past}(q)$ and $\operatorname{fut}(p)=\operatorname{fut}(q)$ up to null sets. This is an
equivalence relation, and its classes are the \emph{twin classes}.

\begin{lemma}[comparable pairs and twins]\label{lem:twins}
For $\nu\times\nu$-almost every pair $p<q$ in $I$ we have $V(p,q)>0$. The set of pairs of twins is $\nu\times\nu$-null. In
particular no twin class has positive measure.
\end{lemma}

\begin{proof}
For almost every $p$ the interval $F=(p,y)$ is typical by Lemma~\ref{lem:pastfuture}. By the same lemma applied in $F$,
almost every $r\in F$ has a past in $F$ of positive measure, and that past is $(p,r)$. This is the first claim. For twins
$p<q$ we have $(p,q)=\operatorname{fut}(p)\cap\operatorname{past}(q)$, and up to a null set this is $\operatorname{fut}(q)\cap\operatorname{past}(q)=\emptyset$. So $V(p,q)=0$, and
the comparable pairs of twins form a null set by the first claim. The incomparable pairs of twins lie in the first set of
\eqref{eq:IVstar}. Finally, if $C$ is a twin class then $C\times C$ consists of pairs of twins, so $\nu(C)=0$.
\end{proof}

\subsubsection*{No cuts}

A \emph{cut} of a typical interval $I$ is a measurable set $A\subset I$ with $0<\nu(A)<1$ such that $p<q$ for almost every
$(p,q)\in A\times A^c$, where $A^c=I\setminus A$. We call $A^c$ the \emph{upper part} of the cut, and the \emph{mass} of
the cut is $u=\nu(A^c)$.

\begin{theorem}\label{thm:cut}
Let $D$ be the law of a self-similar space that satisfies Axiom~\AxP. If some typical interval has a cut, then $D$ is the
chain law. Equivalently, if $D$ is not the chain law, then no typical interval of any self-similar space with law $D$ is,
up to null sets, an ordinal sum of two parts of positive measure.
\end{theorem}

In particular, a space in which a set of pairs of positive measure spans intervals of positive volume that are ordinal sums
of two parts of positive measure is not a self-similar space with Axiom~\AxP, unless its law is the chain law. This
applies to lexicographic sums over a chain, lexicographic powers and hierarchical series compositions.

\begin{proof}
\emph{Step 0: cuts are canonical.} Let $A$ be a cut of mass $u$. For almost every $z\in A$ the set $\operatorname{fut}(z)$ contains $A^c$
up to a null set, so $b(z)\ge u$. For almost every $z\in A^c$ the set $\operatorname{fut}(z)\cap A$ is null, because almost every
$w\in A$ is below $z$, so $b(z)\le u$. The set $\{z\in A^c:b(z)=u\}$ is null. Indeed, almost all of its points have
future equal to $A^c$ up to a null set, so if it had positive measure, then for almost every pair of its points each
would be above the other. The set $E'=\{z\in A:b(z)=u\}$ is null as well. Indeed, almost all of its points have future
equal to $A^c$ up to a null set, so for almost every $z\in E'$ the set $\{z'\in A:z<z'\}$ is null. Hence almost every pair in
$E'\times E'$ is incomparable and has equal futures up to null sets, and \eqref{eq:IVstar} applies. So, up to null sets,
\begin{equation}\label{eq:cut}
A=\{b\ge u\},\qquad b>u\text{ a.e.\ on }A,\qquad b<u\text{ a.e.\ on }A^c,\qquad \nu\{b<u\}=u .
\end{equation}
Consequently $u\in(0,1)$ is the mass of a cut if and only if $\nu\{b<u\}=u$ and $p<q$ for almost every
$(p,q)\in\{b\ge u\}\times\{b<u\}$. By Lemma~\ref{lem:orderstat} this is a property of $D$. Let $T$ be the set of masses of
cuts together with $0$ and $1$. Then $T$ is the same for all typical intervals.

\medskip\noindent\emph{Step 1: $T$ is closed.} Let $u_n\in T\cap(0,1)$ converge monotonically to $u\in(0,1)$, with cuts
$A_n=\{b\ge u_n\}$. If $u_n$ increases, put $A=\bigcap_nA_n$, so that $A^c=\bigcup_nA_n^c$. If $u_n$ decreases, put
$A=\bigcup_nA_n$, so that $A^c=\bigcap_nA_n^c$. In both cases $\nu(A^c)=\lim u_n=u$, and every $(p,q)\in A\times A^c$ lies
in $A_n\times A_n^c$ for some $n$. So $p<q$ for almost every $(p,q)\in A\times A^c$, since a countable union of null
exceptional sets is null. So $A$ is a cut of mass $u$.

\medskip\noindent\emph{Step 2: if $T=[0,1]$, then $D$ is the chain law.} If $T=[0,1]$ then $\nu\{b<u\}=u$ for all
$u\in(0,1)$, so $b$ is uniformly distributed, and for every rational $u\in(0,1)$ almost every pair in
$\{b\ge u\}\times\{b<u\}$ is comparable. Almost every pair $(z,z')$ has $b(z)\ne b(z')$ and is separated by a rational
number in this way, so almost every pair is comparable. Hence $D_2(\text{comparable})=1$, and every $D_m$ is carried by
linear orders and, being invariant under permutations of the labels, is the uniform distribution on them.

\medskip\noindent\emph{Step 3: a gap leads to a contradiction.} Suppose that $T\ne[0,1]$ and that $T\cap(0,1)$ is not
empty. By Step~1 the set $(0,1)\setminus T$ is open, and it is not empty. Each of its components is an interval
$(u_1,u_2)$ with $u_1,u_2\in T$. Some component has $u_1>0$ or $u_2<1$, since otherwise $T=\{0,1\}$. Reversing the order
turns self-similar spaces with Axiom~\AxP\ into such spaces, because the conditions are symmetric. It turns the chain law
into the chain law and $T$ into $1-T$. So we may assume that there is a component $(u_1,u_2)$ with $u_1>0$, and we fix it.

Let $A_u=\{b\ge u\}$. The set $A_1=\{b\ge1\}$ is null, because $a>0$ almost everywhere (Lemma~\ref{lem:pastfuture}) and
$a+b\le1$. Let
\[
L=A_{u_1}^c=\{b<u_1\},\qquad B=A_{u_1}\setminus A_{u_2}=\{u_1\le b<u_2\}.
\]
Then $\nu(L)=u_1$ and $\nu(B)=u_2-u_1>0$.

(a) We have $u_1<b<u_2$ almost everywhere on $B$, by \eqref{eq:cut}.

(b) \emph{For almost every $z\in B$ we have $u_1/b(z)\in T$.} For almost every $z\in B$ the set $F_z=\operatorname{fut}(z)$ is a typical
interval. It contains $L$ up to a null set, because $z\in A_{u_1}$. Moreover $F_z\setminus L\subset B$ up to a null set,
because $z\notin A_{u_2}$, or because $A_{u_2}$ is null if $u_2=1$. The normalised measure of $L$ in $F_z$ is
$u_1/b(z)<1$, and $L$ is the upper part of a cut of $F_z$, because
$(F_z\setminus L)\times L\subset A_{u_1}\times A_{u_1}^c$.

(c) \emph{For almost every $z\in B$ we have $T\cap[0,u_1]=(b(z)\,T)\cap[0,u_1]$.} The number $0$ belongs to both sides.
Let $u\in T$ with $0<u\le u_1$. Then $A_u^c\subset L\subset F_z$ up to a null set, and $A_u^c$ is the upper part of a cut of
$F_z$, as $F_z\setminus A_u^c\subset A_u$. Its normalised mass is $u/b(z)$, so $u/b(z)\in T$. Conversely let $t\in T$ with
$0<t\le u_1/b(z)$, and let $C$ be the upper part of the cut of $F_z$ of mass $t$. By \eqref{eq:cut} in $F_z$, applied to
the cuts with upper parts $C$ and $L$, we have $C\subset L$ up to a null set. We claim that $C$ is the upper part of a cut
of $I$. For points $w\in F_z\setminus C$ we use the cut property in $F_z$. Almost every $w\in I\setminus F_z$ lies in
$A_{u_1}$, because $L\subset F_z$ up to a null set, and $C\subset A_{u_1}^c$ up to a null set, so $w<w'$ for almost every
$w'\in C$. This proves the claim. The mass of this cut is $t\,b(z)$, so $t\,b(z)\in T$.

(d) \emph{We have $u_2<1$, and $b(z)u_2\le u_1$ for almost every $z\in B$.} By (b) the number $w=u_1/b(z)$ lies in $T$, and
$u_1<w<1$ by (a). Since $(u_1,u_2)$ misses $T$, we have $w\ge u_2$. So $u_2<1$ and $b(z)u_2\le u_1$.

(e) \emph{The function $b$ is almost everywhere constant on $B$.} By (c) and (d), for almost every $z\in B$ the numbers
$b(z)u_1$ and $b(z)u_2$ lie in $T$, and no point of $T$ lies strictly between them, since such a point $u$ would give
$u/b(z)\in T\cap(u_1,u_2)$. So $(b(z)u_1,b(z)u_2)$ is a component of $(0,1)\setminus T$. If $b(z)<b(z')$ for two such
points, the two components are different, hence disjoint. So $b(z)u_2\le b(z')u_1$, that is,
$b(z')\ge b(z)u_2/u_1>u_2$ by (a), which contradicts $b(z')<u_2$. Hence there is a number $\beta$ with $b=\beta$ almost
everywhere on $B$.

(f) \emph{Contradiction.} We use \cite[Lemma~5.3]{Janson}: ``Let $(S,\mathcal F,\mu,\prec)$ be an ordered probability
space, and let $g(x):=\mu\{z\in S:z\prec x\}$. Then, the set $\{(x,y)\in S^2:x\prec y\text{ and }g(x)\ge g(y)\}$ is a null
set in $S^2$.'' Applied to the reversed order on $I$, it says that the set $\{(p,q):p<q,\ b(p)\le b(q)\}$ is null. So by (e)
almost every pair in $B\times B$ is incomparable. But by (a) and (b), for almost every $z\in B$,
$\nu(\operatorname{fut}(z)\cap B)=\beta-u_1>0$. This is a contradiction.

So either $T=\{0,1\}$, and no typical interval has a cut, or $T=[0,1]$, and $D$ is the chain law.
\end{proof}

The next theorem does not need Axiom~\AxP. We state it here because it complements Theorem~\ref{thm:cut}: the first
theorem excludes decompositions in series, and part (b) of the second excludes decompositions in parallel.

\begin{theorem}\label{thm:directed}
Let $I$ be a typical interval of a self-similar space with law $D$, and let $d$ be the dimension of $D$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item For every $t\in(0,1)$ and $\varepsilon>0$ the set $\{z:a(z)^{1/d}>t-\varepsilon,\ b(z)^{1/d}>1-t-\varepsilon\}$ has
positive measure. In particular $\esssup a=\esssup b=1$.
\item \textup{(No parallel splitting.)} There is no measurable $A\subset I$ with $0<\nu(A)<1$ such that almost every pair in
$A\times A^c$ is incomparable.
\item \textup{(Directedness.)} For almost every pair $(p,q)$ the set $\operatorname{past}(p)\cap\operatorname{past}(q)$ of common lower bounds and the
set $\operatorname{fut}(p)\cap\operatorname{fut}(q)$ of common upper bounds have positive measure.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The first claim is Theorem~\ref{thm:clock}\ref{C5}. Letting $t\to1$ and $t\to0$, with $\varepsilon\to0$, gives the
second.

(b) Suppose there is such a set $A$. For almost every $z\in A$ we have $\operatorname{fut}(z)\subset A$ up to a null set, so
$b(z)\le\nu(A)$. Likewise $b(z)\le1-\nu(A)$ for almost every $z\in A^c$. So
$\esssup b\le\max(\nu(A),1-\nu(A))<1$, which contradicts (a).

(c) Let $\varepsilon\in(0,1)$ and $E=\{b>1-\varepsilon\}$, which has positive measure by (a). By Fubini's theorem
\[
\iint\nu(\operatorname{past}(p)\cap\operatorname{past}(q)\cap E)\,\dd\nu(p)\,\dd\nu(q)=\int_Eb(w)^2\,\dd\nu(w)\ge(1-\varepsilon)^2\,\nu(E),
\]
while the integrand on the left is at most $\nu(E)$. So the set of pairs with $\nu(\operatorname{past}(p)\cap\operatorname{past}(q))>0$ has measure at
least $(1-\varepsilon)^2$, for every $\varepsilon$. The proof for upper bounds is the same, with $a$ in place of $b$.
\end{proof}

Part (c) shows in particular that $a(z)>0$ and $b(z)>0$ for almost every point $z$ of a typical interval of any
self-similar space. So Lemma~\ref{lem:pastfuture} does not need Axiom~\AxP.

\subsubsection*{The canonical model}

We use the following definitions and results of Janson \cite{Janson}. By \cite[Definition~1.1]{Janson}, ``An ordered
probability space $(S,\mathcal F,\mu,\prec)$ is a probability space $(S,\mathcal F,\mu)$ equipped with a partial order
$\prec$ such that $\{(x,y):x\prec y\}$ is a measurable subset of $S\times S$''. Partial orders are strict there, as they are
here. A \emph{kernel} on such a space is a measurable function $W:S\times S\to[0,1]$ such that $W(x,y)>0$ implies
$x\prec y$, and $W(x,y)>0$, $W(y,z)>0$ imply $W(x,z)=1$. The indicator function $\one[x\prec y]$ is a kernel. For a
measurable function $W:S\times S\to[0,1]$, $P(n,W)$ is the random relation on $\{1,\dots,n\}$ obtained from $n$ independent
points $x_1,\dots,x_n$ of $S$ by putting $i$ below $j$ with probability $W(x_i,x_j)$, independently for different pairs
given the points. For $W=\one[x\prec y]$ it is the order induced by the points. The set of measurable functions
$[0,1]^2\to[0,1]$ is denoted by $\mathcal W([0,1])$, and $\mathcal B$ and $\lambda$ are the Borel $\sigma$-field and
Lebesgue measure on $[0,1]$.

\smallskip
\noindent\textbf{\cite[Lemma~6.7]{Janson}.} \emph{``Let $W\in\mathcal W([0,1])$. Then the following are equivalent. (i) For
every finite $n$, $P(n,W)$ is a.s.\ a poset.'' \textup{[\dots]} ``(iii) There exists a partial order $\prec$ on $[0,1]$ and a
kernel $W'$ on $([0,1],\mathcal B,\lambda,\prec)$ such that $W=W'$ a.e.''} The two further equivalent conditions, (ii) and
(iv), are not used here.

\smallskip
Twins are defined on \cite[p.~27]{Janson}: ``$x_1,x_2\in S$ are twins if $W(x_1,y)=W(x_2,y)$ and $W(y,x_1)=W(y,x_2)$ for
a.e.\ $y\in S$. We say that $W$ is almost twinfree if there exists a null set $N\subset S$ such that there are no twins
$x_1,x_2\in S\setminus N$ with $x_1\ne x_2$.'' For $W=\one[x\prec y]$ these are the twins defined before
Lemma~\ref{lem:twins}. We call an ordered probability space \emph{almost twin-free} if the kernel $\one[x\prec y]$ is almost
twinfree.

\smallskip
\noindent\textbf{\cite[Theorem~7.1]{Janson}.} \emph{``Suppose that $W_1:S_1^2\to[0,1]$ and $W_2:S_2^2\to[0,1]$ are two
kernels defined on two ordered probability spaces $(S_1,\mathcal F_1,\mu_1,\prec_1)$ and $(S_2,\mathcal F_2,\mu_2,\prec_2)$
such that $(S_1,\mu_1)$ and $(S_2,\mu_2)$ are Borel spaces \textup{[\dots]}. Then the following are equivalent.
\textup{[\dots]} (iv) The random posets $P(n,W_1)$ and $P(n,W_2)$ have the same distribution for every finite $n$.
\textup{[\dots]} If further $W_2$ is almost twinfree, then these are also equivalent to: (viii) There exists a measure
preserving map $\varphi:S_1\to S_2$ such that $W_1=W_2^\varphi$ a.s., i.e.\ $W_1(x,y)=W_2(\varphi(x),\varphi(y))$ a.e.\ on
$S_1^2$. If both $W_1$ and $W_2$ are almost twinfree, then these are also equivalent to: (ix) There exists a measure
preserving map $\varphi:S_1\to S_2$ such that $\varphi$ is a bimeasurable bijection of $S_1\setminus N_1$ onto
$S_2\setminus N_2$ for some null sets $N_1\subset S_1$ and $N_2\subset S_2$, and $W_1=W_2^\varphi$ a.s.''}

\smallskip
We also use that an atomless Borel probability measure on a Polish space is carried to $([0,1],\lambda)$ by a Borel
isomorphism \cite[Theorem~17.41]{Kechris}.

\begin{theorem}[canonical model]\label{thm:model}
Let $D$ be the law of a self-similar space that satisfies Axiom~\AxP.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
\item\label{M1} There is an ordered probability space $M=M_D=([0,1],\mathcal B,\lambda,\prec)$, with $\prec$ a Borel subset
of $[0,1]^2$, whose whole-space sample laws are $D_m$, $m\ge1$, and which is almost twin-free. It is unique: two such spaces
are related by a measure-preserving bimeasurable bijection off null sets that preserves the order almost everywhere.
\item\label{M2} For every typical interval $I$ of every self-similar space with law $D$, with no assumption on the
$\sigma$-field of the space, there is a measurable measure-preserving map $\sigma_I:(I,\nu)\to(M,\lambda)$ with
\[
p<q\iff\sigma_I(p)\prec\sigma_I(q)\qquad\text{for }\nu\times\nu\text{-almost every }(p,q).
\]
The same holds for a whole space $X$ in place of $I$ if the whole-space sample laws of $X$ are $D_m$, $m\ge1$.
\item\label{M3} The map $\sigma_I$ is unique up to the group $\Aut(M)$ of measure-preserving almost-everywhere bijections of
$M$ that preserve $\prec$ almost everywhere: if $\sigma$ and $\sigma'$ both satisfy \ref{M2}, then
$\sigma'=\tau\circ\sigma$ almost everywhere for some $\tau\in\Aut(M)$.
\item\label{M4} $M$ is a self-similar space with law $D$, and it satisfies Axiom~\AxP.
\item\label{M5} If $(I,\nu)$ is a Borel space and almost twin-free, then $\sigma_I$ is a bijection off null sets. In general
it is not \textup{(}Remark~\ref{rem:pullback}\textup{)}.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Construction from one typical interval $I$.} Let $\mathcal F$ be the $\sigma$-field of $I$ and let
$R=\{(p,q):p<q\}\in\mathcal F\otimes\mathcal F$. There is a countably generated $\sigma$-field
$\mathcal F_0\subset\mathcal F$ with $R\in\mathcal F_0\otimes\mathcal F_0$. All sections $\operatorname{past}(q)$ and $\operatorname{fut}(p)$ lie in
$\mathcal F_0$, and $L^1=L^1(I,\mathcal F_0,\nu)$ is separable. Define
\[
\Phi:I\to L^1\times L^1,\qquad\Phi(p)=(\Phi_1(p),\Phi_2(p))=(\one_{\operatorname{past}(p)},\one_{\operatorname{fut}(p)}).
\]
The map $\Phi$ is $\mathcal F_0$-measurable, because $p\mapsto\|\one_{\operatorname{past}(p)}-f\|_1$ and $p\mapsto\|\one_{\operatorname{fut}(p)}-f\|_1$
are $\mathcal F_0$-measurable for every $f\in L^1$ by Fubini's theorem. Let $\mathcal G=\Phi^{-1}(\text{Borel sets})$ and
$\lambda_0=\nu\circ\Phi^{-1}$, a Borel probability measure on the Polish space $M_0=L^1\times L^1$.

\medskip\noindent\emph{The relation is a function of $(\Phi(p),\Phi(q))$.} Fix a nested sequence of finite partitions
$\mathcal P_1,\mathcal P_2,\dots$ of $I$, each refining the one before, that together generate $\mathcal F_0$. For
$f\in L^1$ and $p\in I$ let $\operatorname{ev}(f,p)$ be the $\limsup$ over $n$ of the average of $f$ over the cell of
$\mathcal P_n$ that contains $p$, where the average over a null cell is read as $0$. The function $\operatorname{ev}$ is
jointly measurable. Because the partitions are nested, the averages form a martingale for each $f$, and by martingale
convergence $\operatorname{ev}(f,\cdot)=f$ almost everywhere. Let $h=\one_R$. For each $q$ we have
$h(\cdot,q)=\one_{\operatorname{past}(q)}=\operatorname{ev}(\Phi_1(q),\cdot)$ almost everywhere. So by Fubini's theorem
$h(p,q)=\operatorname{ev}(\Phi_1(q),p)$ for almost every $(p,q)$, and $h$ is almost everywhere equal to an
$\mathcal F_0\otimes\mathcal G$-measurable function. Symmetrically $h(p,q)=\operatorname{ev}(\Phi_2(p),q)$ almost
everywhere, and this is a $\mathcal G\otimes\mathcal F_0$-measurable function. Let $P=\E[\,\cdot\mid\mathcal G]$ on
$L^1$. For the product measure on $\mathcal F_0\otimes\mathcal F_0$ we have
\[
\E[\,\cdot\mid\mathcal G\otimes\mathcal F_0]=P\otimes\mathrm{Id},\qquad
\E[\,\cdot\mid\mathcal F_0\otimes\mathcal G]=\mathrm{Id}\otimes P .
\]
The function $h$ is fixed by both operators, hence by their product
$P\otimes P=\E[\,\cdot\mid\mathcal G\otimes\mathcal G]$. So there is a Borel function $U:M_0\times M_0\to\{0,1\}$ with
\[
\one[p<q]=U(\Phi(p),\Phi(q))\qquad\text{for }\nu\times\nu\text{-almost every }(p,q).
\]

\medskip\noindent\emph{Twin-freeness.} For almost every $p$ we have $U(\Phi(\cdot),\Phi(p))=\one_{\operatorname{past}(p)}$ and
$U(\Phi(p),\Phi(\cdot))=\one_{\operatorname{fut}(p)}$ $\nu$-almost everywhere. So for $\lambda_0$-almost every $\xi=(f_1,f_2)\in M_0$ we
have $U(\Phi(\cdot),\xi)=f_1$ and $U(\xi,\Phi(\cdot))=f_2$ $\nu$-almost everywhere. The set $M_1$ of such $\xi$ is
measurable and has full measure. If $\xi=(f_1,f_2)$ and $\xi'=(f_1',f_2')$ in $M_1$ are twins for $U$, then $f_1=f_1'$ and
$f_2=f_2'$ in $L^1$, so $\xi=\xi'$. Hence $U$ is almost twin-free on $(M_0,\lambda_0)$. The measure $\lambda_0$ has no atom.
Indeed, an atom of a Borel probability measure on a Polish space is, up to a null set, a point, and the preimage under
$\Phi$ of a point of positive measure would consist of pairwise twins and have positive $\nu$-measure, which contradicts
Lemma~\ref{lem:twins}.

\medskip\noindent\emph{Transfer to $[0,1]$ and regularisation.} Let $\theta:(M_0,\lambda_0)\to([0,1],\lambda)$ be a Borel
isomorphism that carries $\lambda_0$ to $\lambda$, and put $W(s,t)=U(\theta^{-1}(s),\theta^{-1}(t))$. The random relation
$P(n,W)$ has the law $D_n$, so it is almost surely a poset. By \cite[Lemma~6.7]{Janson}, (i)$\Rightarrow$(iii), there are a
partial order $\prec_0$ on $[0,1]$ and a kernel $W'$ on $([0,1],\mathcal B,\lambda,\prec_0)$ with $W'=W$ almost everywhere.
Define $s\prec t$ if and only if $W'(s,t)>0$ and $s\ne t$. If $W'(s,s)>0$, then $s\prec_0s$, which is impossible. So
$W'$ vanishes on the diagonal, the condition $s\ne t$ is automatic, and $\prec$ is irreflexive with graph $\{W'>0\}$, which
is a Borel set. If $s\prec t$ and $t\prec r$, then $W'(s,r)=1$ because $W'$ is a kernel, so $s\prec r$. Hence $\prec$ is a
strict partial order. Since $W$ is $\{0,1\}$-valued and $W'=W$ almost everywhere, $\one[s\prec t]=W'(s,t)=W(s,t)$ for
almost every $(s,t)$. Changing a function on a null set of $[0,1]^2$ changes, for almost every $s$, its sections at $s$ only
on null sets, so $\one[\prec]$ is almost twin-free. Put $M=([0,1],\mathcal B,\lambda,\prec)$ and $\sigma_I=\theta\circ\Phi$.
This proves the existence in \ref{M1} and \ref{M2} for this interval $I$.

\medskip\noindent\emph{Whole spaces.} Let $X$ be an ordered probability space whose whole-space sample laws are $D_m$. The
construction applies to $X$ in place of $I$, provided that $\lambda_0$ has no atom, and for this we need that no set of
pairwise twins in $X$ has positive measure. The proof of Lemma~\ref{lem:orderstat} uses only that the whole-space sample
laws are $D_m$. For independent points $z_1,z_2$ the measures of $\operatorname{past}(z_1)\mathbin{\triangle}\operatorname{past}(z_2)$ and
$\operatorname{fut}(z_1)\mathbin{\triangle}\operatorname{fut}(z_2)$ are almost surely limits of label frequencies. So the probability that $z_1$ and
$z_2$ are twins is determined by $D$. It is $0$ in a typical interval by Lemma~\ref{lem:twins}, so it is $0$ in $X$.

\medskip\noindent\emph{Other intervals, uniqueness.} Let $J$ be another typical interval of any self-similar space with law
$D$, or a whole space whose whole-space sample laws are $D_m$. The same construction gives a space $M^J$ and a map
$\sigma^J:J\to M^J$. The indicator functions of the orders of $M$ and $M^J$ are kernels on Borel ordered probability spaces
with the same laws of $P(n,\cdot)$, and both are almost twin-free. So \cite[Theorem~7.1]{Janson}, (iv)$\Rightarrow$(ix), gives
an almost-everywhere isomorphism $\varphi:M^J\to M$, and we put $\sigma_J=\varphi\circ\sigma^J$. The same implication,
applied to any two spaces as in \ref{M1}, gives the uniqueness in \ref{M1}. This proves \ref{M1} and \ref{M2}.

\medskip\noindent\emph{Proof of \ref{M3}.} Let $\gamma$ be the law of $(\sigma(p),\sigma'(p))$ on $M\times M$, where $p$ has
law $\nu$. Both marginals of $\gamma$ are $\lambda$, and for $\gamma\times\gamma$-almost every $((s,s'),(t,t'))$ we have
$s\prec t$ if and only if $s'\prec t'$, and $t\prec s$ if and only if $t'\prec s'$. Disintegrate $\gamma$ over the first
coordinate into probability measures $\gamma_s$. For almost every $s$ and $\gamma_s\times\gamma_s$-almost every $(s',s'')$ we
have
\[
s'\prec t'\iff s\prec t\iff s''\prec t'\qquad\text{for }\gamma\text{-almost every }(t,t'),
\]
and therefore $s'\prec t'$ if and only if $s''\prec t'$ for $\lambda$-almost every $t'$. In the same way $t'\prec s'$ if and
only if $t'\prec s''$ for $\lambda$-almost every $t'$. So $s'$ and $s''$ are twins. Since they almost surely avoid the
exceptional null set in the definition of almost twin-freeness, $s'=s''$. So $\gamma_s$ is a point mass for almost every
$s$, and $\gamma$ is carried by the graph of a measurable map $\tau$, which is measure-preserving. By symmetry $\tau$ is
invertible almost everywhere, and it preserves $\prec$ almost everywhere. By construction $\sigma'=\tau\circ\sigma$ almost
everywhere.

\medskip\noindent\emph{Proof of \ref{M4}.} This also follows at once from Lemma~\ref{lem:transfer}, because the whole-space
sample laws of $M$ are $D_m$ and Axiom~\AxP\ is a property of $D$; we give a direct argument. Let $I$ be a typical interval and $\sigma=\sigma_I$. For almost every $(p,q)$ with
$p<q$, the sets $(p,q)$ and $\sigma^{-1}\bigl((\sigma(p),\sigma(q))_M\bigr)$ agree up to a null set, where the subscript
denotes an interval of $M$, and the orders agree almost everywhere on them. So if $V(p,q)>0$, then by \ref{T3}
$\Lw_m(\sigma(p),\sigma(q))=\Lw_m(p,q)=D_m$ for all $m$, for almost every such $(p,q)$. As $\sigma\times\sigma$ maps
$\nu\times\nu$ to $\lambda\times\lambda$, almost every pair $s\prec t$ of $M$ with an interval of positive measure has the
laws $D_m$. This is \ref{S2}. Condition \ref{S1} holds because $D_3$ gives positive probability to the chain $1<2<3$
(Lemma~\ref{lem:threechain}). Condition \ref{S3} and Axiom~\AxP\ are properties of $D$.

\medskip\noindent\emph{Proof of \ref{M5}.} If $(I,\nu)$ is a Borel space and almost twin-free, then
\cite[Theorem~7.1]{Janson}, (iv)$\Rightarrow$(ix), gives a measure-preserving map $\varphi:I\to M$ that is a bimeasurable
bijection off null sets and satisfies $p<q$ if and only if $\varphi(p)\prec\varphi(q)$ for almost every $(p,q)$. So $\varphi$
has the property in \ref{M2}, and by \ref{M3} there is $\tau\in\Aut(M)$ with $\sigma_I=\tau\circ\varphi$ almost everywhere.
Hence $\sigma_I$ is a bijection off null sets.
\end{proof}

Theorem~\ref{thm:model} answers the question how two typical intervals with the same law are related as sets. Both are
almost-everywhere pull-backs of the same space $M_D$, and they are isomorphic off null sets if both are almost twin-free
Borel spaces. In general they need not be isomorphic off null sets, as the following remark shows.

\begin{remark}[null twin fibres]\label{rem:pullback}
Let $X$ be a self-similar space that satisfies Axiom~\AxP. The pull-back $X\times[0,1]$, with $(x,s)<(y,t)$ if and only if
$x<y$, is again a self-similar space with the same law, and it satisfies Axiom~\AxP. All points of a fibre
$\{x\}\times[0,1]$ are twins. The twin classes in a typical interval are null by Lemma~\ref{lem:twins}, and
\eqref{eq:IVstar}, which concerns almost every pair, does not exclude them. So self-similar spaces with Axiom~\AxP\ are not
determined by $D$ up to isomorphism off null sets. Only the almost twin-free model is. This does not affect statements about
the law $D$. For statements about points one has to pass to the twin-free model, which plays the role of the ``reduced''
spaces of Bollob\'as and Brightwell \cite{BB}.
\end{remark}

What structure do the similarities between sub-intervals form? For a typical interval $J$ of $M$ itself there is the map
$\sigma_J:J\to M$, unique up to $\Aut(M)$, which divides $\lambda$ by $\lambda(J)$. This is all that we prove. Whether
$\sigma_J$ is injective off null sets is the following question.

\begin{question}[hereditary twin-freeness]\label{q:hereditary}
Let $M$ be the almost twin-free model of a law $D$ that satisfies Axiom~\AxP. Does the following hold for almost every
typical interval $J$ of $M$? There is a null set $N\subset J$ such that, if $p,r\in J\setminus N$ satisfy
$\operatorname{past}(p)\cap J=\operatorname{past}(r)\cap J$ and $\operatorname{fut}(p)\cap J=\operatorname{fut}(r)\cap J$ up to null sets, then $p=r$.
\end{question}

The answer is yes when $M$ is the model of an interval of a homogeneous cone: in an interval $J$ of a cone order, the set
$\operatorname{past}(p)\cap J$ is the open interval from the lower corner of $J$ to $p$, and two different points $p$ give sets that
differ by a set of positive measure. We do not know a proof in general, and we do
not know a self-similar space with Axiom~\AxP\ for which the answer is no.

\begin{remark}[the similarity semigroup, conditional]\label{rem:semigroup}
Suppose that the answer to Question~\ref{q:hereditary} is yes for $M$. Then for almost every typical interval $J$ of $M$ the
map $\iota_J=\sigma_J^{-1}:M\to J$ is an almost-everywhere order embedding of $M$ into itself that multiplies the measure by
$\lambda(J)$ and has image $J$. Up to null sets, and for almost every interval, the image under $\iota_J$ of a typical
interval is a typical interval. In this almost-everywhere sense the maps $\iota_J\circ\tau$, $\tau\in\Aut(M)$, form a
semigroup $\mathcal S$ under composition. It acts transitively on the typical intervals: each of them is the image of $M$
under an element of $\mathcal S$, and the elements with image $J$ are the maps $\iota_J\circ\tau$, so they form one coset of
$\Aut(M)$. The measure of the image is a
homomorphism from $\mathcal S$ to $((0,1],\times)$. This is the abstract counterpart of the affine similarities of an
interval of a homogeneous cone. Without a positive answer to Question~\ref{q:hereditary} we only have partial maps onto $M$
that need not be injective: a sub-interval may have strictly more twins than $M$, namely points of $J$ that are
distinguished only by points outside $J$.
\end{remark}
% ---- end sec-structure.tex ----
% ---- begin sec-plane.tex ----
\section{The plane}\label{sec:plane}

In this section we determine the laws of all self-similar spaces that are given by a measure on the plane with the
product order. There are exactly two of them, the chain law and the square law.

\subsection{Setting and result}\label{sec:planesetting}

Let $\pi$ be a Borel probability measure on $\R^2$ whose two marginals have no atoms. For $p=(p_1,p_2)$ and
$q=(q_1,q_2)$ in $\R^2$ we write $p<q$ if and only if $p_1<q_1$ and $p_2<q_2$, and we write
$R(p,q)=(p_1,q_1)\times(p_2,q_2)$ for the open rectangle, which is the empty set unless $p<q$. So $R(p,q)$ is the
interval $(p,q)$ of the ordered probability space $(\R^2,<,\pi)$, and its volume is $V(p,q)=\pi(R(p,q))$. For $p<q$
with $V(p,q)>0$ let $\pi_{p,q}$ be the restriction of $\pi$ to $R(p,q)$, normalised. As in Section~\ref{sec:setting},
$\Lw_m(p,q)$ is the law of the order induced by $m$ independent samples from $\pi_{p,q}$.

We assume throughout this section that $(\R^2,<,\pi)$ is self-similar in the sense of
Definition~\ref{def:selfsim}, that is, that \ref{S1}, \ref{S2} and \ref{S3} hold, and we denote its law by
$D=(D_m)_{m\ge1}$.

\begin{theorem}\label{thm:plane}
Let $\pi$ be a Borel probability measure on $\R^2$ whose two marginals have no atoms, and suppose that
$(\R^2,<,\pi)$ is self-similar with law $D$. Then $D$ is the chain law $\Ch$ or the square law $\Sq$. Both occur.
\end{theorem}

The proof uses only \ref{S1}, \ref{S2}, \ref{S3} and the absence of atoms in the two marginals. It uses no
smoothness, no density, no group action and no orientation of the coordinates. Every step works with volumes of
rectangles between comparable points, which are determined by the order. Hypothesis \ref{S3} is needed only to exclude
the antichain law (Example~\ref{ex:antichain}).

The following elementary facts are used throughout.
\begin{enumerate}[label=\textup{(F\arabic*)},leftmargin=3.2em]
\item\label{pl:F1} Vertical and horizontal lines are $\pi$-null, because the marginals have no atoms. So independent
samples from $\pi$, or from any $\pi_{p,q}$, almost surely have pairwise distinct first coordinates and pairwise
distinct second coordinates, and boundaries of rectangles are null.
\item\label{pl:F2} The function $V$ is continuous on $\R^2\times\R^2$. Indeed $R(p,q)$ and $R(p',q')$ differ by a
subset of four strips, each between two parallel lines at distance $|p_i-p_i'|$ or $|q_i-q_i'|$. The $\pi$-measure of
a strip between the lines $x=s$ and $x=s'$ is $|F(s)-F(s')|$, where $F$ is the distribution function of the first
marginal, which is continuous; the same holds for horizontal strips.
\item\label{pl:F3} We denote by $S$ the closed support of $\pi$, and we put
\[
\cG=\{(p,q)\in S\times S:\ p<q,\ V(p,q)>0\}.
\]
The elements of $\cG$ are called \emph{good pairs}.
\item\label{pl:F4} If two probability measures on a space are at total variation distance $\eta$, their $m$-fold
products are at total variation distance at most $m\eta$. Hence for any two such measures the laws of the order of $m$
samples differ by at most $m\eta$ in total variation.
\item\label{pl:F5} If $f$ is a continuous function on a compact set $K$ and $\lambda$ is a finite Borel measure on
$K$, then the $\lambda$-essential supremum of $f$ equals the maximum of $f$ over the closed support of $\lambda$.
\item\label{pl:F6} A probability measure on $[0,1]^n$ is determined by its mixed moments, by the Weierstrass
approximation theorem.
\end{enumerate}

\subsection{Every good pair has the law \texorpdfstring{$D$}{D}}

\begin{lemma}\label{lem:every}
$\Lw_m(p,q)=D_m$ for every $(p,q)\in\cG$ and every $m$.
\end{lemma}

\begin{proof}
Let $O=\{(p,q):p<q,\ V(p,q)>0\}$, an open subset of $\R^4$ by \ref{pl:F2}. On $O$ the map $(p,q)\mapsto\pi_{p,q}$ is
continuous in total variation: as $(p',q')\to(p,q)$ we have $\pi(R(p,q)\mathbin{\triangle}R(p',q'))\to0$ by
\ref{pl:F2}, and $V(p',q')\to V(p,q)>0$. By \ref{pl:F4} the map $(p,q)\mapsto\Lw_m(p,q)$ is continuous on $O$. So the
set
\[
T=\{(p,q)\in O:\ \Lw_m(p,q)=D_m\text{ for all }m\}
\]
is closed in $O$, and by \ref{S2}, applied to the countably many $m$, its complement in $O$ is $\pi\times\pi$-null.
Let $(p,q)\in\cG$ and let $N\times N'$ be any product of open neighbourhoods of $p$ and $q$ contained in $O$. Since
$p$ and $q$ are in $S$, we have $(\pi\times\pi)(N\times N')=\pi(N)\,\pi(N')>0$, so $N\times N'$ meets $T$. Hence
$(p,q)$ is in the closure of $T$ in $O$, which is $T$.
\end{proof}

The set $\cG$ is not empty: by \ref{S1} the open set $O$ has positive $\pi\times\pi$-measure, so it meets the support
$S\times S$ of $\pi\times\pi$.

For $(p,q)\in\cG$ we write $I=R(p,q)$, $\pi_I=\pi_{p,q}$, and $V_I=V/V(p,q)$ for the normalised volume in $I$; the
closure of $I$ is $\overline I$. We shall use the following consequences.
\begin{enumerate}[label=\textup{(C\arabic*)},leftmargin=3.2em]
\item\label{pl:C1} The support $\supp\pi_I$ is contained in $S\cap\overline I$ and contains $S\cap I$, because a point
of $S$ in the open set $I$ has small neighbourhoods inside $I$, and these have positive measure.
\item\label{pl:C2} If $x,y\in S$ satisfy $p\le x$ and $y\le q$ coordinatewise, $x<y$ strictly, and $V(x,y)>0$, then
$(x,y)\in\cG$, so Lemma~\ref{lem:every} applies to it. In words, sub-intervals with corners in the support are good.
\item\label{pl:C3} Any functional of $\pi_I$ that is determined by the laws $\Lw_m(p,q)$, $m\ge1$, has the same value
for all $(p,q)\in\cG$.
\end{enumerate}

\subsection{Positivity}

\begin{lemma}\label{lem:positive}
Let $(p,q)\in\cG$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{pl:posa} Three independent samples $x,y,z$ from $\pi_I$ satisfy $x<y<z$ with positive probability.
\item\label{pl:posb} There is $z\in S\cap I$ with $V(p,z)>0$ and $V(z,q)>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{pl:posa} By Lemma~\ref{lem:every} and \ref{S3}, the open set $\{(x,y)\in I^2:x<y\}$ has positive
$\pi\times\pi$-measure, so it contains a point $(a,b)$ of $S\times S$. Then $a\in S\cap R(p,b)$, so $V(p,b)>0$ and
$(p,b)\in\cG$ by \ref{pl:C2}. The same argument in $R(p,b)$ gives $(a',b')\in S\times S$ with $p<a'<b'<b$. The open
set $\{(x,y,z)\in I^3:x<y<z\}$ contains the point $(a',b',b)$ of $S^3$, so it has positive measure.

\ref{pl:posb} The probability in \ref{pl:posa} equals the integral of $V_I(p,z)\,V_I(z,q)$ over $z$ with respect to
$\pi_I$, since, given the middle point $z$, the other two points must fall in $R(p,z)$ and in $R(z,q)$. The integral is
positive, so the integrand is positive on a set of positive $\pi_I$-measure, and $\pi_I$-almost every point lies in
$\supp\pi_I$; so it is positive at some point of $\supp\pi_I$. Such a point lies in the open rectangle $I$,
since $V(p,z)>0$ forces $p<z$ and $V(z,q)>0$ forces $z<q$.
\end{proof}

\subsection{Chain values}\label{sec:chainvalues}

Bollob\'as and Brightwell \cite{BB} proved for box-spaces that the chain values defined below are powers $n^{-d}$
\cite[Theorem~1]{BB}, and that $\mu^{1/d}$ obeys a reverse triangle inequality
\cite[Theorem~2 and Corollary~3]{BB}. Box-spaces are defined by exact scale-isomorphisms between intervals, and their
suprema are over all points. Here we prove the same statements under the hypotheses of Theorem~\ref{thm:plane}, with
maxima over chains of support points. Lemma~\ref{lem:every} is what makes this possible. The arguments of
Lemmas~\ref{lem:powerlaw} and~\ref{lem:reverse} follow theirs.

For $(p,q)\in\cG$ and $n\ge1$, an \emph{$n$-chain of $(p,q)$} is a sequence $p=x_0,x_1,\dots,x_n=q$ with
$x_1,\dots,x_{n-1}\in S$. Its \emph{value} is $\min_{0\le i<n}V(x_i,x_{i+1})$, which is zero unless
$x_0<x_1<\dots<x_n$. We define
\[
g_n(p,q)=\frac{1}{V(p,q)}\;\max\{\text{value of }(x_i):\ (x_i)\text{ an $n$-chain of }(p,q)\}.
\]
The maximum exists: the value is continuous in $(x_1,\dots,x_{n-1})$ by \ref{pl:F2}, and the points range over the
compact set $(S\cap\overline I)^{n-1}$, since points outside $\overline I$ give value $0$.

\begin{lemma}\label{lem:chainvalues}
$g_n(p,q)$ is the same number $g_n$ for all $(p,q)\in\cG$. Moreover $0<g_n\le1/n$ and $g_{n+1}\le g_n$.
\end{lemma}

\begin{proof}
Let $f(x_1,\dots,x_{n-1})=\min_iV_I(x_i,x_{i+1})$ on $\overline I^{\,n-1}$. A chain through a point of the boundary of
$I$ has value $0$, so by \ref{pl:C1} the maximum of $f$ over $(S\cap\overline I)^{n-1}$ equals the maximum of $f$ over
$(\supp\pi_I)^{n-1}=\supp(\pi_I^{n-1})$, which by \ref{pl:F5} is the $\pi_I^{n-1}$-essential supremum of $f$. The law
of $f$ under $\pi_I^{n-1}$ is determined by the laws $\Lw_m(p,q)$. Indeed, for integers $k_0,\dots,k_{n-1}\ge0$,
\[
\E\Bigl[\one\{x_1<\dots<x_{n-1}\}\prod_{i=0}^{n-1}V_I(x_i,x_{i+1})^{k_i}\Bigr]
\]
is the probability that, among $n-1+\sum_ik_i$ independent samples, the first $n-1$ form the chain
$x_1<\dots<x_{n-1}$ and $k_i$ further specified samples lie between $x_i$ and $x_{i+1}$ (below $x_1$ for $i=0$, above
$x_{n-1}$ for $i=n-1$). This is an event about the order of the samples. Let $E$ be the event $x_1<\dots<x_{n-1}$.
The moments above are the moments of the finite measure $B\mapsto\P\bigl(E,\ (V_I(x_i,x_{i+1}))_{0\le i<n}\in B\bigr)$
on $[0,1]^n$, whose total mass $\P(E)$ is the moment with all $k_i=0$; by \ref{pl:F6}, applied after division by the total mass if it is not zero, they determine this measure. Off $E$ some
rectangle $R(x_i,x_{i+1})$ with $0<i<n-1$ is empty, so $f=0$ there. Hence the law of $f$ is $(1-\P(E))\delta_0$ plus the
image of this measure under the minimum of the coordinates, and it is determined by the laws $\Lw_m(p,q)$. So by \ref{pl:C3} the essential supremum is the same
for all good pairs.

We have $g_n\le1/n$ because the rectangles $R(x_i,x_{i+1})$ of a chain are pairwise disjoint subsets of $I$. We have
$g_{n+1}\le g_n$ because deleting $x_1$ from an $(n+1)$-chain gives an $n$-chain whose first piece $R(p,x_2)$ contains
$R(x_1,x_2)$, so its value is not smaller.

Finally, $g_2>0$ by Lemma~\ref{lem:positive}\ref{pl:posb}. The concatenation argument in the proof of
Lemma~\ref{lem:powerlaw}, which uses only positivity of the two factors, gives $g_{2n}\ge g_2g_n$. So $g_{2^j}>0$ for
all $j$, and $g_n>0$ for all $n$ by monotonicity.
\end{proof}

\begin{lemma}[{\cite[Theorem~1]{BB}} for box-spaces]\label{lem:powerlaw}
$g_{mn}=g_mg_n$ for all $m,n\ge1$. Hence there is a number $d\in[1,\infty)$ with $g_n=n^{-d}$ for all $n$.
\end{lemma}

\begin{proof}
We first prove $g_{mn}\ge g_mg_n$. Let $(p,q)\in\cG$, and assume $g_m>0$ and $g_n>0$. Take an $m$-chain $(x_i)$ of
$(p,q)$ of value $g_mV(p,q)>0$. Each $(x_i,x_{i+1})$ is in $\cG$ by \ref{pl:C2}. Inside each take an $n$-chain of
value $g_nV(x_i,x_{i+1})\ge g_ng_mV(p,q)$. The concatenation is an $mn$-chain of $(p,q)$ with that value.

Next we prove $g_{mn}\le g_mg_n$. Take an $mn$-chain $(y_j)$ of $(p,q)$ of value $g_{mn}V(p,q)>0$. The coarse chain
$y_0,y_n,\dots,y_{mn}$ is an $m$-chain of $(p,q)$, so for some $i$ we have $V(y_{in},y_{(i+1)n})\le g_mV(p,q)$. This
pair is in $\cG$, because it has positive measure and \ref{pl:C2} applies, and $y_{in},\dots,y_{(i+1)n}$ is an
$n$-chain of it, so the value of this $n$-chain is at most $g_nV(y_{in},y_{(i+1)n})\le g_ng_mV(p,q)$. Its value is at
least $g_{mn}V(p,q)$.

It remains to derive the power law. Put $d_n=-\log g_n/\log n$ for $n\ge2$; by Lemma~\ref{lem:chainvalues}, $d_n\ge1$
and $d_n$ is finite. For $k,n\ge2$ and $t\ge1$ choose $s\ge0$ with $k^s\le n^t<k^{s+1}$. Monotonicity and
multiplicativity give $g_k^{s}\ge g_n^{t}\ge g_k^{s+1}$, that is,
\[
s\,d_k\log k\le t\,d_n\log n\le(s+1)\,d_k\log k,
\]
while $s\log k\le t\log n<(s+1)\log k$. Dividing, we get
\[
\frac{s}{s+1}\le\frac{d_n}{d_k}\le\frac{s+1}{s},
\]
and we let $t\to\infty$.
\end{proof}

From now on $d$ is the exponent of Lemma~\ref{lem:powerlaw}, and we write $\tau(x,y)=V(x,y)^{1/d}$.

\begin{lemma}[{\cite[Corollary~3]{BB}} for box-spaces]\label{lem:reverse}
Let $(p,q)\in\cG$ and let $x\in S$ with $p<x<q$, $V(p,x)>0$ and $V(x,q)>0$. Then
$\tau(p,x)+\tau(x,q)\le\tau(p,q)$.
\end{lemma}

\begin{proof}
Put $u=\tau(p,x)/\tau(p,q)$ and $w=\tau(x,q)/\tau(p,q)$, both in $(0,1)$, and suppose that $u+w>1$. Choose integers
$r,s\ge1$ with $1-w<r/(r+s)<u$. The pairs $(p,x)$ and $(x,q)$ are in $\cG$. Concatenating an $r$-chain of $(p,x)$ of
value $r^{-d}V(p,x)$ with an $s$-chain of $(x,q)$ of value $s^{-d}V(x,q)$ gives an $(r+s)$-chain of $(p,q)$, so
\[
\min(r^{-d}u^d,\,s^{-d}w^d)\le(r+s)^{-d}.
\]
So $u/r\le1/(r+s)$ or $w/s\le1/(r+s)$, that is, $r/(r+s)\ge u$ or $r/(r+s)\le1-w$. This is a contradiction.
\end{proof}

The next lemma says that optimal chains are geodesics.

\begin{lemma}\label{lem:geodesic}
Let $(p,q)\in\cG$ and let $x_0<x_1<\dots<x_n$ be an $n$-chain of $(p,q)$ of value $g_nV(p,q)$; we call such a chain
\emph{optimal}. Then for all $0\le i<j\le n$
\[
V(x_i,x_j)=\Bigl(\frac{j-i}{n}\Bigr)^{d}\,V(p,q).
\]
Moreover, for each piece $(x_i,x_{i+1})$ there is a point $y_i\in S$ such that $V(x_i,y_i)$ and $V(y_i,x_{i+1})$ are
both at least $2^{-d}V(x_i,x_{i+1})$, and inserting such points into all pieces gives an optimal $2n$-chain.
\end{lemma}

\begin{proof}
All pieces have positive measure, so all pairs $(x_i,x_j)$, $i<j$, are in $\cG$ by \ref{pl:C2}.

For the lower bound, $x_i,\dots,x_j$ is a $(j-i)$-chain of $(x_i,x_j)$ of value at least $n^{-d}V(p,q)$, and its value
is at most $g_{j-i}V(x_i,x_j)=(j-i)^{-d}V(x_i,x_j)$. So $\tau(x_i,x_j)\ge\frac{j-i}{n}\,\tau(p,q)$.

For the upper bound we apply Lemma~\ref{lem:reverse} in $(p,q)$ at $x_j$ and then in $(p,x_j)$ at $x_i$, omitting the
trivial steps when $i=0$ or $j=n$. This gives
\[
\tau(p,x_i)+\tau(x_i,x_j)+\tau(x_j,q)\le\tau(p,q).
\]
With the lower bound for the two outer terms,
\[
\tau(x_i,x_j)\le\Bigl(1-\frac in-\frac{n-j}{n}\Bigr)\tau(p,q)=\frac{j-i}{n}\,\tau(p,q).
\]

For the refinement, the first part gives $V(x_i,x_{i+1})=n^{-d}V(p,q)$ exactly. The point $y_i$ exists because
$g_2=2^{-d}$. The new chain has value at least $(2n)^{-d}V(p,q)=g_{2n}V(p,q)$.
\end{proof}

\subsection{Planarity: the cell identity}\label{sec:cells}

For real $d\ge1$ and integers $r\ge2$ put
\[
\Delta_d(r)=r^d-2(r-1)^d+(r-2)^d,\qquad\text{with }0^d=0.
\]
This is non-negative because $t\mapsto t^d$ is convex, and $\Delta_1(r)=0$.

\begin{lemma}\label{lem:cells}
Let $(p,q)\in\cG$ and let $x_0<\dots<x_n$ be an optimal $n$-chain, $x_i=(a_i,b_i)$. For $0\le k,l<n$ let
$Q_{kl}=(a_k,a_{k+1})\times(b_l,b_{l+1})$ and $m_{kl}=\pi(Q_{kl})/V(p,q)$. Then
\[
m_{kk}=n^{-d},\qquad m_{kl}+m_{lk}=n^{-d}\,\Delta_d(|k-l|+1)\quad\text{for }k\ne l.
\]
\end{lemma}

\begin{proof}
The $a_i$ are strictly increasing, and so are the $b_i$. For $i<j$ the rectangle
$R(x_i,x_j)=(a_i,a_j)\times(b_i,b_j)$ is the union of the cells $Q_{kl}$ with $i\le k,l<j$ and of a subset of finitely
many vertical and horizontal lines, which is null by \ref{pl:F1}. So by Lemma~\ref{lem:geodesic}
\[
M(i,j):=\sum_{i\le k,l<j}m_{kl}=\Bigl(\frac{j-i}{n}\Bigr)^{d}\qquad(0\le i<j\le n),
\]
and we put $M(i,i)=0$. For $j=i+1$ this is $m_{ii}=n^{-d}$. For $j\ge i+2$ consider the index squares
$A=[i,j)^2$, $B=[i+1,j)^2$ and $C=[i,j-1)^2$. They satisfy
\[
B\cap C=[i+1,j-1)^2,\qquad A\setminus(B\cup C)=\{(i,j-1),(j-1,i)\}.
\]
Indeed, a pair $(k,l)$ of $A$ outside $B$ has $k=i$ or $l=i$, a pair of $A$ outside $C$ has $k=j-1$ or $l=j-1$, and
$i\ne j-1$. So
\[
M(i,j)-M(i+1,j)-M(i,j-1)+M(i+1,j-1)=m_{i,j-1}+m_{j-1,i},
\]
and the left side is $n^{-d}\Delta_d(j-i)$.
\end{proof}

This is the essential place where the plane is used: in the plane, the intervals between the points of a chain are unions
of cells of one product grid. In the square law, with the diagonal chain, all cells have mass $n^{-2}$, and
$\Delta_2=2$.

\subsection{Geodesic coordinates}\label{sec:geodesiccoords}

Let $\rho_d$ be the following finite measure on $[0,1]^2$, of total mass $2$. For $d>1$ it is the measure with density
$d(d-1)|t-s|^{d-2}\,\dd s\,\dd t$. For $d=1$ it is twice the image of Lebesgue measure on $[0,1]$ under
$s\mapsto(s,s)$. For $0\le s_1<s_2\le1$,
\begin{equation}\label{eq:rhosquare}
\rho_d([s_1,s_2]^2)=2(s_2-s_1)^d.
\end{equation}
For $d>1$ this holds because the integral of $d(d-1)(t-s)^{d-2}$ over the triangle $s_1<s<t<s_2$ is
$\int_{s_1}^{s_2}d(t-s_1)^{d-1}\,\dd t=(s_2-s_1)^d$, and we double it. For $d=1$ it is clear. For $n\ge1$ let
\[
Q^n_{kl}=\Bigl[\frac kn,\frac{k+1}n\Bigr)\times\Bigl[\frac ln,\frac{l+1}n\Bigr),\qquad0\le k,l<n.
\]
The measure $\rho_d$ gives no mass to horizontal or vertical lines, and it is invariant under the transposition
$(s,t)\mapsto(t,s)$. So \eqref{eq:rhosquare} and the inclusion-exclusion of Lemma~\ref{lem:cells} give
\begin{equation}\label{eq:rhocells}
\rho_d(Q^n_{kk})=2n^{-d},\qquad\rho_d(Q^n_{kl})=n^{-d}\,\Delta_d(|k-l|+1)\quad\text{for }k\ne l.
\end{equation}
Let $W(s)=\rho_d([0,s]\times[0,1])$. Then $W$ is continuous and strictly increasing on $[0,1]$, with $W(0)=0$ and
$W(1)=2$. Indeed, for $d>1$ its derivative is $d\bigl(s^{d-1}+(1-s)^{d-1}\bigr)>0$, and for $d=1$ we have $W(s)=2s$.

\begin{lemma}\label{lem:coords}
Let $(p,q)\in\cG$ and $I=R(p,q)$. There is a continuous map $\Psi=(\psi_1,\psi_2):\overline I\to[0,1]^2$, with
$\psi_1$ depending only on the first coordinate and $\psi_2$ only on the second, both non-decreasing, such that
$\nu:=\Psi_\#\pi_I$, the image of $\pi_I$, satisfies:
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{pl:coordsa} the two marginals of $\nu$ have no atoms;
\item\label{pl:coordsb} $\nu+\nu^T=\rho_d$, where $\nu^T$ is the image of $\nu$ under transposition.
\end{enumerate}
In particular, if $d=1$, then $\nu$ is carried by the diagonal $\{s=t\}$. If $d>1$, then $\nu\le\rho_d$, so $\nu$ is
absolutely continuous with respect to Lebesgue measure, with a density $h$ satisfying
$0\le h\le d(d-1)|t-s|^{d-2}$.
\end{lemma}

\begin{proof}
\emph{Step 1: a dyadic geodesic.} By Lemma~\ref{lem:geodesic} there are optimal $2^j$-chains $X_j$ of $(p,q)$,
$j\ge0$, with $X_j$ contained in $X_{j+1}$: we start with $X_0=\{p,q\}$ and refine by midpoints. We index the points of
$X_j$ as $x(i/2^j)$, $0\le i\le2^j$; this is consistent across levels. So $x(s)=(a(s),b(s))$ is defined for dyadic
$s\in[0,1]$, $x(0)=p$, $x(1)=q$, the functions $a$ and $b$ are strictly increasing, and Lemma~\ref{lem:cells} holds at
every level $n=2^j$ for the chain $x(0),x(1/n),\dots,x(1)$.

\emph{Step 2: standardising.} Let
\begin{align*}
F_1(t)&=\pi_I\bigl((p_1,t)\times(p_2,q_2)\bigr)\quad\text{for }t\in[p_1,q_1],\\
F_2(t)&=\pi_I\bigl((p_1,q_1)\times(p_2,t)\bigr)\quad\text{for }t\in[p_2,q_2].
\end{align*}
These functions are continuous by \ref{pl:F1}, non-decreasing, and go from $0$ to $1$. For dyadic $s$ put
$A(s)=F_1(a(s))$ and $B(s)=F_2(b(s))$. Fix a level $n=2^j$ and dyadic $s<s'$ that are multiples of $1/n$. Then
$A(s')-A(s)$ is the $\pi_I$-mass of the columns $k$ with $s\le k/n<s'$, that is, the sum of $m_{kl}$ over those $k$ and
all $l$; and $B(s')-B(s)$ is the sum of $m_{lk}$ over those $k$ and all $l$. Hence by Lemma~\ref{lem:cells} and
\eqref{eq:rhocells}, with all sums over $k$ restricted to those $k$,
\begin{equation}\label{eq:ABW}
\begin{aligned}
A(s')-A(s)+B(s')-B(s)
&=\sum_k\Bigl[2m_{kk}+\sum_{l\ne k}(m_{kl}+m_{lk})\Bigr]\\
&=\sum_k\rho_d\Bigl(\Bigl[\frac kn,\frac{k+1}n\Bigr)\times[0,1)\Bigr)=W(s')-W(s).
\end{aligned}
\end{equation}
Also $A(s')-A(s)\ge\sum_km_{kk}>0$, and the same holds for $B$. So $A$ and $B$ are strictly increasing on the dyadics,
with increments bounded by those of $W$. We extend them to $[0,1]$ by $A(s)=\sup\{A(r):r\text{ dyadic},\ r\le s\}$, and
the same for $B$. Then $A$ and $B$ are strictly increasing, because between two reals lie two dyadics. They are also
continuous: for reals $s<s'$ and dyadics $r\le s$, $r'\ge s'$,
\[
A(s')-A(s)\le A(r')-A(r)\le W(r')-W(r),
\]
which tends to $W(s')-W(s)$ as $r\to s$ and $r'\to s'$. Since $A(0)=B(0)=0$ and $A(1)=B(1)=1$, the functions $A$ and
$B$ are increasing homeomorphisms of $[0,1]$.

\emph{Step 3: the map.} Put $\psi_1=A^{-1}\circ F_1$, $\psi_2=B^{-1}\circ F_2$,
$\Psi(x)=(\psi_1(x_1),\psi_2(x_2))$ for $x=(x_1,x_2)$, and $\nu=\Psi_\#\pi_I$. We claim that $\nu(Q^n_{kl})=m_{kl}$ for
every $n=2^j$. Write $a_k=a(k/n)$ and $b_l=b(l/n)$. Then $\Psi^{-1}(Q^n_{kl})$ is the set of $x$ with
\[
F_1(a_k)\le F_1(x_1)<F_1(a_{k+1})\quad\text{and}\quad F_2(b_l)\le F_2(x_2)<F_2(b_{l+1}).
\]
If $a_k<x_1<a_{k+1}$, then $F_1(a_k)\le F_1(x_1)\le F_1(a_{k+1})$. Conversely, $F_1(a_k)\le F_1(x_1)<F_1(a_{k+1})$
forces $x_1<a_{k+1}$, and it forces $x_1>a_k$ unless $F_1(x_1)=F_1(a_k)$. The same holds for the second coordinate. So
$\Psi^{-1}(Q^n_{kl})$ and the cell $Q_{kl}$ of Lemma~\ref{lem:cells} differ by a subset of four sets of the form
$\{x:F_i(x_i)=c\}$. Each of these is $\pi_I$-null: the level set $\{t:F_1(t)=c\}$ is a closed interval $[t_1,t_2]$, the
strip $(t_1,t_2)\times(p_2,q_2)$ has $\pi_I$-mass $F_1(t_2)-F_1(t_1)=0$, and its two boundary lines are null; the same
argument applies to $F_2$. This proves the claim.

\emph{Proof of \ref{pl:coordsa}.} Summing the claim over $l$, the first marginal of $\nu$ gives to
$[k/n,(k+1)/n)$ the mass
\[
A\Bigl(\frac{k+1}n\Bigr)-A\Bigl(\frac kn\Bigr)\le W\Bigl(\frac{k+1}n\Bigr)-W\Bigl(\frac kn\Bigr),
\]
which tends to $0$ uniformly in $k$ as $n\to\infty$. So it has no atoms. The same holds for the second marginal.

\emph{Proof of \ref{pl:coordsb}.} The measures $\nu+\nu^T$ and $\rho_d$ are finite measures on $[0,1]^2$ that give no
mass to the lines $s=1$ and $t=1$. They agree on every dyadic cell $Q^n_{kl}$, $n=2^j$, by the claim,
Lemma~\ref{lem:cells} and \eqref{eq:rhocells}: for $k\ne l$ we have $m_{kl}+m_{lk}=n^{-d}\Delta_d(|k-l|+1)$, and for
$k=l$ we have $2m_{kk}=2n^{-d}$. The dyadic cells together with the empty set are closed under intersection and
generate the Borel sets of $[0,1)^2$, and the whole of $[0,1)^2$ is the cell of level $n=1$; so the two measures are
equal, by the uniqueness of the extension of a finite measure from a family of sets closed under intersection.

If $d=1$, then $\rho_1$ is carried by the diagonal, and $\nu\le\rho_1$. If $d>1$, then $\nu\le\rho_d$, which has a
density.
\end{proof}

The next lemma transfers \ref{S2} to the measure $\nu$.

\begin{lemma}\label{lem:transferplane}
In the setting of Lemma~\ref{lem:coords}, let $z_1<z_2$ be points of the closed support of $\nu$ with
$\nu(R(z_1,z_2))>0$. Then the order of $m$ independent samples from the normalised restriction of $\nu$ to
$R(z_1,z_2)$ has law $D_m$, for every $m$.
\end{lemma}

\begin{proof}
The map $\Psi$ is continuous on the compact set $\overline I$, so $\Psi(\supp\pi_I)$ is compact and carries $\nu$.
Hence $\supp\nu$ is contained in $\Psi(\supp\pi_I)$. Choose points $u_1,u_2\in\supp\pi_I\subset S$ with
$\Psi(u_1)=z_1$ and $\Psi(u_2)=z_2$. Because $\psi_1$ and $\psi_2$ are non-decreasing, $z_1<z_2$ forces $u_1<u_2$, and
$\Psi^{-1}(R(z_1,z_2))$ is contained in $R(u_1,u_2)$. The difference $R(u_1,u_2)\setminus\Psi^{-1}(R(z_1,z_2))$ is
contained in the union of the four sets $\{x:\psi_i(x_i)=(z_j)_i\}$, $i,j\in\{1,2\}$, where $(z_j)_i$ is the $i$th
coordinate of $z_j$. These sets are $\pi_I$-null by Lemma~\ref{lem:coords}\ref{pl:coordsa}. So
\[
\pi(R(u_1,u_2))=V(p,q)\,\nu(R(z_1,z_2))>0,
\]
the pair $(u_1,u_2)$ is in $\cG$, and the normalised restriction of $\nu$ to $R(z_1,z_2)$ is the image under $\Psi$ of
$\pi_{u_1,u_2}$.

Finally, $\Psi$ preserves the order of almost every sample. Indeed $x<y$ implies $\Psi(x)\le\Psi(y)$ coordinatewise,
and $\Psi(x)<\Psi(y)$ implies $x<y$; and two independent samples have images with equal first coordinates, or with
equal second coordinates, with probability $0$, again by Lemma~\ref{lem:coords}\ref{pl:coordsa}. So the order law is
$\Lw_m(u_1,u_2)=D_m$ by Lemma~\ref{lem:every}.
\end{proof}

\subsection{Absolutely continuous implies square}

\begin{lemma}\label{lem:acsquare}
Let $\nu$ be a probability measure on $[0,1]^2$ with a density $h$ with respect to Lebesgue measure, and suppose that
there are laws $D_m$ such that for all $z_1<z_2$ in $\supp\nu$ with $\nu(R(z_1,z_2))>0$ the order of $m$ samples from
the normalised restriction of $\nu$ to $R(z_1,z_2)$ has law $D_m$. Then $D$ is the square law.
\end{lemma}

\begin{proof}
By the Lebesgue differentiation theorem, for the squares $z+[-r,r]^2$, almost every $z$ is a Lebesgue point of $h$.
Choose such a $z$ in the open square with $h(z)>0$; this is possible because the set $\{h>0\}$ has positive measure.
Let $0<\varepsilon<h(z)/16$ and choose $r>0$ so small that $Q=z+[-r,r]^2$ lies in the unit square and
\[
\int_Q|h-h(z)|\,\dd\Leb\le\varepsilon(2r)^2.
\]
The squares $Q_-=z+[-r,-r/2]^2$ and $Q_+=z+[r/2,r]^2$ have $\nu$-mass at least $h(z)r^2/4-4\varepsilon r^2>0$, so there
are $z_1\in\supp\nu\cap Q_-$ and $z_2\in\supp\nu\cap Q_+$. Then $z_1<z_2$, and $R=R(z_1,z_2)$ lies in $Q$ and contains
$z+(-r/2,r/2)^2$. Writing $|R|=\Leb(R)$, we have $|R|\ge r^2$ and
$\bigl|\nu(R)-h(z)|R|\bigr|\le4\varepsilon r^2$, so $\nu(R)\ge(h(z)-4\varepsilon)r^2>0$. The total variation distance
between the normalised restriction $\nu_R$ and the uniform law on $R$ is
\begin{align*}
\frac12\int_R\Bigl|\frac{h}{\nu(R)}-\frac1{|R|}\Bigr|\,\dd\Leb
&\le\frac{1}{2\,\nu(R)}\Bigl[\int_R|h-h(z)|\,\dd\Leb+\bigl|h(z)|R|-\nu(R)\bigr|\Bigr]\\
&\le\frac{4\varepsilon r^2}{(h(z)-4\varepsilon)r^2}=\frac{4\varepsilon}{h(z)-4\varepsilon}.
\end{align*}
The order of $m$ uniform points of a rectangle has the square law, by an affine map of each coordinate. By
\ref{pl:F4}, $D_m$ is within $4m\varepsilon/(h(z)-4\varepsilon)$ of the square law in total variation. Let
$\varepsilon\to0$.
\end{proof}

\subsection{Proof of the theorem, and two corollaries}

\begin{proof}[Proof of Theorem~\ref{thm:plane}]
The set $\cG$ is non-empty, as shown after Lemma~\ref{lem:every}. Fix $(p,q)\in\cG$ and let $d\in[1,\infty)$ be the
exponent of Lemma~\ref{lem:powerlaw}. Let $\Psi$ and $\nu$ be as in Lemma~\ref{lem:coords}.

\emph{Case $d=1$.} The measure $\nu$ is carried by the diagonal $\{s=t\}$. Let $X,Y$ be independent samples from
$\pi_I$. Then $\Psi(X),\Psi(Y)$ are independent samples from $\nu$; they lie on the diagonal and have distinct first
coordinates almost surely, by Lemma~\ref{lem:coords}\ref{pl:coordsa}, so $\Psi(X)<\Psi(Y)$ or $\Psi(Y)<\Psi(X)$. Since
$\psi_1$ and $\psi_2$ are non-decreasing, $\Psi(X)<\Psi(Y)$ implies $X<Y$. So $X$ and $Y$ are comparable almost surely,
and by Lemma~\ref{lem:every} $D_2=\Lw_2(p,q)$ gives probability $1$ to comparability. Hence under $D_m=\Lw_m(p,q)$ all
pairs are comparable almost surely, that is, the order is linear. The $m$ samples are exchangeable, so it is the
uniform random linear order, and $D$ is the chain law.

\emph{Case $d>1$.} The measure $\nu$ has a density, and by Lemma~\ref{lem:transferplane} it satisfies the hypothesis of
Lemma~\ref{lem:acsquare}. So $D$ is the square law.

Both laws occur: the uniform measure on the diagonal of the unit square satisfies the hypotheses with the chain law,
and Lebesgue measure on the unit square satisfies them with the square law.
\end{proof}

\begin{corollary}\label{cor:dimonetwo}
Under the hypotheses of Theorem~\ref{thm:plane} the exponent $d$ of Lemma~\ref{lem:powerlaw} is $1$ if $D$ is the chain
law and $2$ if $D$ is the square law.
\end{corollary}

For the square law the value $d=2$ comes from $g_2=\max_{u,v}\min\bigl(uv,(1-u)(1-v)\bigr)=1/4$. No planar
self-similar law has any other ``dimension'' in the sense of Bollob\'as and Brightwell.

The next corollary describes the structure of $\pi$ inside intervals.

\begin{corollary}\label{cor:structure}
Let $\pi$ be as in Theorem~\ref{thm:plane}, let $(p,q)\in\cG$, and let $\Psi=(\psi_1,\psi_2)$ be as in
Lemma~\ref{lem:coords}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $D$ is the chain law, then $\pi$ restricted to $R(p,q)$ is carried by the set
$\{x:\psi_1(x_1)=\psi_2(x_2)\}$, on which any two points $x,y$ with $\psi_1(x_1)\ne\psi_1(y_1)$ are comparable.
\item If $D$ is the square law, then $d=2$, $\rho_2=2\Leb$, and $\pi$ restricted to $R(p,q)$ and normalised is, after
the coordinatewise change of variables $\Psi$, a measure with a density $h$ such that $0\le h\le2$ and
$h(s,t)+h(t,s)=2$ almost everywhere.
\end{enumerate}
\end{corollary}

We do not claim that $h=1$, that is, that the copula of $\pi_{p,q}$ is the product copula.

\subsection{Remarks and examples}\label{sec:planeremarks}

\begin{example}[\ref{S3} cannot be dropped]\label{ex:antichain}
Hypothesis \ref{S3} excludes exactly the \emph{antichain law}, in which $D_m$ is concentrated on the order without
relations. Let $\pi$ put mass $1/3$ on each of the three decreasing segments
\[
L_k=\{(k+t,\,k+1-t):0<t<1\},\qquad k=0,1,2,
\]
with the uniform distribution on each. The marginals have no atoms. Two points of the same segment are incomparable.
For $p\in L_0$ and $q\in L_2$ we have $p<q$, and $R(p,q)$ contains $[1,2]^2$, hence all of $L_1$, and no point of $L_0$
or $L_2$ (a point of $L_0$ to the right of $p$ lies below $p$). For $p\in L_0$, $q\in L_1$, or $p\in L_1$, $q\in L_2$,
the rectangle $R(p,q)$ has measure $0$. So \ref{S1} holds, and \ref{S2} holds with $D_m$ the antichain law, for every
pair $p<q$ of points of these segments with $V(p,q)>0$, hence for almost every pair. Hypothesis \ref{S3} fails.

Conversely, if \ref{S3} fails, then $D_2$ gives probability $0$ to comparability and $D$ is the antichain law. So
without \ref{S3} there are exactly three laws: antichain, chain and square.
\end{example}

\begin{remark}
Axiom~\AxP\ of Definition~\ref{def:axiomP} is not used in this section. The chain law and the square law satisfy it, so
by Theorem~\ref{thm:plane} it holds automatically under the hypotheses of the theorem.
\end{remark}

\begin{example}[trivial members and non-members]\label{ex:trivial}
The following cases are elementary. None of them gives a further law.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item A measure with non-atomic marginals on the graph of a strictly increasing function satisfies the hypotheses, with
the chain law.
\item A product of two non-atomic measures, singular or not (for example the product of two Cantor measures), satisfies
the hypotheses, with the square law: every rectangle carries a product measure, which has the order law of the uniform
square.
\item For a measure on a decreasing curve no two points are comparable, so \ref{S1} fails.
\item Consider two parallel increasing curves, for example half the mass on $y=x$ and half on $y=x+0.3$, $0<x<1$. For
$p,q$ on the same line with $q_1-p_1<0.3$ the interval meets only that line, and it is a chain. For $p=(x,x)$ and
$q=(x',x'+0.3)$ with $x'>x$ it meets both lines in sets of positive measure, and a point of one line has
incomparable points on the other. Both kinds of pairs have positive measure, so \ref{S2} fails. If the two curves are
placed so that no rectangle between support points meets both, for example one far to the upper left of the other, then
the measure satisfies the hypotheses, with the chain law.
\item Consider a mixture of the uniform measure on the diagonal and Lebesgue measure on the unit square. For $p,q$ on
the diagonal the interval has a chain part of mass proportional to $q_1-p_1$ and a square part of mass proportional to
$(q_1-p_1)^2$, so the probability of comparability depends on $q_1-p_1$, and \ref{S2} fails.
\end{enumerate}
\end{example}

\paragraph{Where each hypothesis enters.} The absence of atoms in the marginals gives \ref{pl:F1} and \ref{pl:F2},
hence Lemma~\ref{lem:every}, the null grid lines in Lemma~\ref{lem:cells} and the continuity of the marginal
distribution functions in Lemma~\ref{lem:coords}. Hypothesis \ref{S1} gives that $\cG$ is
non-empty. Hypothesis \ref{S2} gives Lemma~\ref{lem:every}. Hypothesis \ref{S3} gives Lemma~\ref{lem:positive}, hence
$g_2>0$ and the finiteness of $d$.

\paragraph{Why the plane.} Lemma~\ref{lem:cells} uses that the rectangles between the points of a chain are unions of
cells of one grid, and that a symmetric function of two indices is recovered from its sums over diagonal squares. In
$\R^k$, $k\ge3$, with the product order the same cells exist, but the sums over diagonal cubes determine only part of
the symmetrised cell masses; and for cone orders there is no grid at all. The argument does not extend as it stands.

\subsection{The statement in the language of Bollob\'as and Brightwell}\label{sec:boxplanar}

We return to the box-spaces of \cite{BB}, described in Section~\ref{sec:boxspaces}. Let $(X,\mathcal F,\mu,<)$ be a
box-space. We say that it has a \emph{planar representation} if there is a measurable map $\iota:X\to\R^2$ such that
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{pl:rep1} the image measure $\iota_\#\mu$ has marginals without atoms, and
\item\label{pl:rep2} for $\mu\times\mu$-almost every pair $(x,y)$ we have $x<y$ in $X$ if and only if
$\iota(x)<\iota(y)$, that is, both coordinates of $\iota(x)$ are strictly smaller.
\end{enumerate}

\begin{corollary}\label{cor:boxplanar}
Let $X$ be a box-space of finite dimension, in which the graph of $<$ is measurable, with a planar representation. Then
for every $m$ the order of $m$
independent random points of $X$ has the same law as the order of $m$ random points of $[0,1]$ (the chain) or of the
unit square with the product order (the spaces $CU_2=CO_2$ of \cite{BB}). In particular the dimension of $X$ in the sense of \cite{BB} is $1$ or $2$.
\end{corollary}

Here finite dimension is meant in the sense of \cite{BB}: for every $n$, the supremum over chains
$0<x_1<\dots<x_{n-1}<1$ of the smallest of the $n$ volumes is positive, where $0$ and $1$ are the least and the
greatest element of $X$.

\begin{proof}
Let $\pi=\iota_\#\mu$ and let $D_m$ be the law of the order of $m$ random points of $X$. Points of $X$ are $\mu$-null,
because an atom of $\mu$ would give an atom of a marginal. By \ref{pl:rep2} and Fubini's theorem, for
$\mu\times\mu$-almost every $(x,y)$ with $x<y$ the following holds: for $\mu$-almost every $z$, $x<z<y$ if and only if
$\iota(x)<\iota(z)<\iota(y)$. So $\iota^{-1}\bigl(R(\iota(x),\iota(y))\bigr)$ equals the interval $(x,y)$ of $X$ up to
a $\mu$-null set, and the equivalence in \ref{pl:rep2} holds for almost every pair of points of that interval. Hence
for almost every such $(x,y)$ with $\mu((x,y))>0$, the law $\Lw_m(\iota(x),\iota(y))$ is the law of the order of $m$
random points of the interval $(x,y)$, which is $D_m$ because the interval is scale-isomorphic to $X$. This is
\ref{S2} for $\pi$.

Finite dimension gives points $x_1<x_2$ with $\mu((0,x_1))$, $\mu((x_1,x_2))$ and $\mu((x_2,1))$ all positive. Every
pair $(x,y)$ with $x\in(0,x_1)$ and $y\in(x_2,1)$ has $x<y$ and $\mu((x,y))\ge\mu((x_1,x_2))>0$, and these pairs have
positive $\mu\times\mu$-measure. This gives \ref{S1} and \ref{S3}. So $\pi$ satisfies the hypotheses of
Theorem~\ref{thm:plane} with the laws $D_m$, and the theorem applies.

For the dimension, the number $g_n$ of Lemma~\ref{lem:chainvalues} is an essential supremum over chains of a good
interval, and almost every good pair is typical; so $g_n$ is the number $g(n)$ of Section~\ref{sec:structure} for the
law $D$, and the exponent of Lemma~\ref{lem:powerlaw} is the number $d$ of Theorem~\ref{thm:clock}. By
Corollary~\ref{cor:bbdim} it is the dimension of $X$ in the sense of \cite{BB}, and by Corollary~\ref{cor:dimonetwo} it
is $1$ or $2$.
\end{proof}
% ---- end sec-plane.tex ----
% ---- begin sec-smooth.tex ----
\section{The smooth case}\label{sec:smooth}

In this section we study orders on open subsets of $\R^n$ that look, near each point $x$, like the order of a cone
$C_x$. We show that in such a space, regular in the sense of Definition~\ref{def:regular}, self-similarity forces all
the tangent cones $C_x$ to be linear copies of one homogeneous cone $K$, and forces the law of the space to be the law
of $K$. The method is to blow up small intervals at a point, which identifies the law with the law of the flat
intervals of $C_x$, and then to apply two theorems of Vignali \cite{Vignali} on cones.

\subsection{Cones and regular spaces}

A \emph{cone} is a closed convex cone $C$ in $\R^n$, $n\ge1$, with non-empty interior and containing no line. This is
the class used in \cite{Vignali}. Let $S$ be the unit sphere, put $C_S=C\cap S$, and let $d(C,C')$ be the Hausdorff
distance between $C_S$ and $C'_S$. For $\varepsilon\in(0,1)$ we define the \emph{widened cone} and the \emph{shrunk
cone}
\[
C^{+\varepsilon}=\{v:\dist(v,C)\le\varepsilon|v|\},\qquad
C^{-\varepsilon}=\{v:\dist(v,\R^n\setminus\inter C)\ge\varepsilon|v|\}.
\]
Both are closed and invariant under positive scalings. They need not be convex. We never use convexity for them;
Lemma~\ref{lem:C4} supplies a convex cone in between when one is needed.

For a cone $C$ we write $p<_Cq$ if $q-p\in\inter C$, and $I_C(p,q)=\{z:p<_Cz<_Cq\}$. This is the \emph{flat order}
of $C$. For $v\in\inter C$ the \emph{flat law} $\Lambda^m(C,v)$ is the law of the order induced by $<_C$ on $m$
independent uniform points of $I_C(0,v)$. It is a probability measure on the finite set $\cO_m$. It is what Vignali
calls the law of the interval $I(0,v)$. If $K$ is a homogeneous cone, that is, if $\Aut(K)$ is transitive on
$\inter K$, then the law of $K$ in the sense of Section~\ref{sec:setting} is the sequence $(\Lambda^m(K,e))_{m\ge1}$
for any $e\in\inter K$.

\begin{definition}\label{def:regular}
A \emph{regular space} is a quadruple $(X,(C_x),<,\mu)$ with the following properties.
\begin{enumerate}[label=\textup{(R\arabic*)},leftmargin=3.2em]
\item\label{R1} $X$ is an open subset of $\R^n$, $n\ge1$, and $x\mapsto C_x$ is a map from $X$ to cones that is
continuous for $d$.
\item\label{R2} $<$ is a strict partial order on $X$, and $\{(x,y):x<y\}$ is a Borel subset of $X\times X$.
\item\label{R3} (First order.) For every $x\in X$ and every $\varepsilon\in(0,1)$ there is a neighbourhood $U$ of $x$
such that for all $y,z\in U$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $z-y\in C_x^{-\varepsilon}$ and $z\ne y$ imply $y<z$;
\item $y<z$ implies $z-y\in C_x^{+\varepsilon}$.
\end{enumerate}
\item\label{R4} (Locality.) For every $x\in X$ and every neighbourhood $U$ of $x$ there is a neighbourhood $U'$ of $x$
such that $y,z\in U'$ and $y<w<z$ imply $w\in U$.
\item\label{R5} $\mu$ has a density $\rho$ with respect to Lebesgue measure, where $\rho:X\to(0,\infty)$ is
continuous and $\int_X\rho=1$.
\end{enumerate}
\end{definition}

Condition \ref{R2} makes the sampling laws well defined. As in Section~\ref{sec:setting}, intervals and volumes in $X$
are $(x,y)=\{z\in X:x<z<y\}$ and $V(x,y)=\mu((x,y))$, and for a pair $x<y$ with $V(x,y)>0$ we write $\Lw_m(x,y)$ for
the law of the order induced by $<$ on $m$ independent samples from $\mu(\,\cdot\mid(x,y))$.

In this section the hypothesis of self-similarity is condition \ref{S2} of Definition~\ref{def:selfsim} only: there
are laws $D_m$ such that $\Lw_m(x,y)=D_m$ for all $m$, for $\mu\times\mu$-almost every pair $x<y$ with $V(x,y)>0$.
Precisely, the set of pairs $x<y$ with $V(x,y)>0$ and $\Lw_m(x,y)\ne D_m$ for some $m$ is contained in a Borel set $N$
of $\mu\times\mu$-measure $0$. Conditions \ref{S1} and \ref{S3} and Axiom~\AxP\ (Definition~\ref{def:axiomP}) will be
conclusions.

\subsection{Four lemmas on cones}

\begin{lemma}\label{lem:C1}
Let $C$ be a cone.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $u\in\inter C$, there are $\varepsilon>0$ and $r>0$ with $B(u,r)\subset C^{-\varepsilon}$.
\item If $u\notin C$, there are $\varepsilon>0$ and $r>0$ with $B(u,r)$ disjoint from $C^{+\varepsilon}$.
\item $C^{-\varepsilon}\setminus\{0\}\subset\inter C$ and $C\subset C^{+\varepsilon}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $s=\dist(u,\R^n\setminus\inter C)>0$, $r=s/2$ and $\varepsilon=s/(2|u|+s)$. For $u'\in B(u,r)$,
\[
\dist(u',\R^n\setminus\inter C)\ge s/2\ge\varepsilon(|u|+s/2)\ge\varepsilon|u'|.
\]

(b) We have $u\ne0$ because $0\in C$, and $s=\dist(u,C)>0$ because $C$ is closed. Take $r=s/2$ and
$\varepsilon=s/(4|u|+2s)$. For $u'\in B(u,r)$,
\[
\dist(u',C)\ge s/2>s/4=\varepsilon(|u|+s/2)\ge\varepsilon|u'|.
\]

(c) If $v\ne0$ and $\dist(v,\R^n\setminus\inter C)\ge\varepsilon|v|>0$, then $v\in\inter C$. The other inclusion is
trivial.
\end{proof}

\begin{lemma}[uniform pointedness]\label{lem:C2}
For a cone $C$ there are a unit vector $\xi$ and numbers $\kappa>0$, $\eta_0\in(0,1)$ such that
$\ip{\xi}{v}\ge\kappa|v|$ for every $v\in C^{+\eta_0}$. Hence, for every $w$, the set
$C^{+\eta_0}\cap(w-C^{+\eta_0})$ is contained in the closed ball of radius $|w|/\kappa$ about $0$.
\end{lemma}

\begin{proof}
Since $C$ contains no line, its dual cone $C^*=\{\xi:\ip{\xi}{c}\ge0\text{ on }C\}$ has non-empty interior. Take a
unit vector $\xi\in\inter C^*$. Then $\ip{\xi}{c}>0$ on $C\setminus\{0\}$, and by compactness of $C_S$ there is
$\kappa>0$ with $\ip{\xi}{c}\ge2\kappa|c|$ on $C$. Let $\eta_0=\kappa/(2\kappa+1)$. For $v\in C^{+\eta_0}$ let $c$ be a
nearest point of $C$. Then $|v-c|\le\eta_0|v|$ and $|c|\ge(1-\eta_0)|v|$, so
\[
\ip{\xi}{v}\ge2\kappa(1-\eta_0)|v|-\eta_0|v|\ge\kappa|v|.
\]
If $v$ and $w-v$ lie in $C^{+\eta_0}$, then
$\kappa|v|\le\ip{\xi}{v}\le\ip{\xi}{v}+\ip{\xi}{w-v}=\ip{\xi}{w}\le|w|$.
\end{proof}

\begin{lemma}[stability]\label{lem:C3}
Let $C$ be a cone and $\varepsilon\in(0,1)$. There is $\delta>0$ such that every cone $C'$ with $d(C,C')<\delta$
satisfies
\begin{enumerate}[label=\textup{(\alph*)}]
\item $C'\subset C^{+\varepsilon}$, and
\item $C^{-\varepsilon}\setminus\{0\}\subset\inter C'$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) holds for $\delta\le\varepsilon$, because a unit vector of $C'$ is within $\delta$ of a point of $C_S$.

(b) Suppose not. Then there are cones $C_k$ with $d(C,C_k)\to0$ and unit vectors
$u_k\in C^{-\varepsilon}\setminus\inter C_k$. Since $C_k$ is convex and $u_k$ is not interior to it, there is a unit
vector $\xi_k$ with $\ip{\xi_k}{c}\ge\ip{\xi_k}{u_k}$ for all $c\in C_k$. As $C_k$ is a cone, the infimum of
$\ip{\xi_k}{\cdot}$ on $C_k$ is $0$ or $-\infty$. It is finite, so it is $0$. Hence $\ip{\xi_k}{c}\ge0$ on $C_k$ and
$\ip{\xi_k}{u_k}\le0$. Pass to a subsequence with $\xi_k\to\xi$ and $u_k\to u$. Then $u\in C^{-\varepsilon}$, which is
closed, and $|u|=1$, so $u\in\inter C$ by Lemma~\ref{lem:C1}(c). Every $c\in C_S$ is a limit of points
$c_k\in(C_k)_S$, so $\ip{\xi}{c}\ge0$. Therefore $\xi\in C^*\setminus\{0\}$. Also $\ip{\xi}{u}\le0$. But
$u-s\xi\in C$ for small $s>0$, which gives $0\le\ip{\xi}{u-s\xi}=\ip{\xi}{u}-s<0$. This is a contradiction.
\end{proof}

\begin{lemma}[a convex cone in between]\label{lem:C4}
Let $C$ be a cone and $\varepsilon\in(0,1)$. There are a cone $\widetilde C$ and a $\delta>0$ with
$C^{+\delta}\subset\widetilde C\subset C^{+\varepsilon}$.
\end{lemma}

\begin{proof}
Take $\xi$ as in Lemma~\ref{lem:C2} and a unit vector $e\in\inter C$. For $\eta\in(0,\varepsilon]$ let
$Tv=v+\eta\ip{\xi}{v}e$. The map $T$ is linear, and it is invertible because $\ip{\xi}{e}>0$. Put
$\widetilde C=T^{-1}(C)$. This is a closed convex cone and a linear image of $C$, hence a cone in our sense. If
$v\in\widetilde C$, then $Tv\in C$ and $|v-Tv|\le\eta|v|$, so $v\in C^{+\varepsilon}$. If $c\in C\setminus\{0\}$, then
$Tc$ is the sum of $c$ and a positive multiple of $e$, so it lies in $C+\inter C\subset\inter C$, and therefore
$c\in\inter\widetilde C$. Thus the compact set $C_S$ lies in the open set $\inter\widetilde C$, and there is
$\delta'>0$ such that every point within $\delta'$ of $C_S$ lies in $\widetilde C$. If $v$ is a unit vector of
$C^{+\delta}$ with $\delta<\delta'/2$, its nearest point $c$ of $C$ satisfies $|v-c/|c||\le2\delta<\delta'$, so
$v\in\widetilde C$.
\end{proof}

\subsection{Examples of regular spaces}

\begin{proposition}[flat spaces]\label{prop:flat}
Let $K$ be a cone, let $X$ be an open subset of $\R^n$, let $y<z$ if and only if $z-y\in\inter K$, let $C_x=K$ for all
$x$, and let $\mu$ be as in \ref{R5}. Then \ref{R1}--\ref{R5} hold. In particular Minkowski space ($K$ the Lorentz
cone), restricted to any open set of finite volume, or with any continuous positive integrable density, is a regular
space.
\end{proposition}

\begin{proof}
We have $\inter K+\inter K\subset\inter K$, and $\inter K\cap(-\inter K)$ is empty because $K$ contains no line. So
$<$ is a strict partial order, and $\{x<y\}$ is open. Condition \ref{R3} holds with $U=X$ by Lemma~\ref{lem:C1}(c). For
\ref{R4}, if $y<w<z$ then $w-y$ and $z-w$ lie in $K$, so $|w-y|\le|z-y|/\kappa$ by Lemma~\ref{lem:C2}. Given a ball
$B(x,r)$ inside $U$, the ball $U'=B(x,r')$ with $r'(1+2/\kappa)\le r$ works.
\end{proof}

The second class of examples comes from cone fields. Let $X$ be open in $\R^n$ and let $x\mapsto C_x$ be continuous, as
in \ref{R1}. A \emph{timelike curve} is a continuous, piecewise $C^1$ map $\gamma:[0,1]\to X$ whose one-sided
derivatives lie in $\inter C_{\gamma(s)}$ at every $s$. We write $y\ll z$ if there is a timelike curve from $y$ to $z$;
this is the \emph{chronological relation}. We call $X$ \emph{strongly causal at $x$} if for every neighbourhood $U$ of
$x$ there is a neighbourhood $U'$ of $x$ such that every timelike curve with both end points in $U'$ lies in $U$.

\begin{proposition}[cone fields]\label{prop:conefield}
Let $(X,(C_x))$ satisfy \ref{R1} and be strongly causal at every point. Then $\ll$ is a strict partial order,
$\{y\ll z\}$ is open in $X\times X$, and \ref{R3} and \ref{R4} hold for $\ll$ at every point. So $(X,(C_x),\ll,\mu)$ is
a regular space for every $\mu$ as in \ref{R5}.
\end{proposition}

\begin{proof}
\emph{Transitivity.} Concatenate curves.

\emph{Choice of neighbourhoods.} Fix $x$ and $\varepsilon$, and let $C=C_x$. By Lemma~\ref{lem:C4} choose a cone
$\widetilde C$ and $\delta>0$ with $C^{+\delta}\subset\widetilde C\subset C^{+\varepsilon}$. By \ref{R1} and
Lemma~\ref{lem:C3} there is $r>0$ with $B(x,r)\subset X$ such that for all $p\in B(x,r)$
\[
C_p\subset C^{+\delta}\subset\widetilde C\qquad\text{and}\qquad C^{-\varepsilon}\setminus\{0\}\subset\inter C_p .
\]
By strong causality there is a neighbourhood $U'\subset B(x,r)$ of $x$ such that timelike curves with end points in
$U'$ stay in $B(x,r)$. We may take $U'$ to be a ball.

\emph{Condition \ref{R3}\textup{(a)} at $x$.} If $y,z\in U'$, $z\ne y$ and $z-y\in C^{-\varepsilon}$, the straight
segment from $y$ to $z$ lies in $U'$, and its derivative $z-y$ lies in $\inter C_p$ at each of its points $p$. So
$y\ll z$.

\emph{Condition \ref{R3}\textup{(b)} at $x$.} If $y,z\in U'$ and $y\ll z$ along $\gamma$, then $\gamma$ lies in
$B(x,r)$ and its derivative lies in $\widetilde C$, which is closed and convex. So $z-y=\int\gamma'$ lies in
$\widetilde C\subset C^{+\varepsilon}$.

\emph{Condition \ref{R4} at $x$.} Given $U$, apply strong causality to obtain $U'$. If $y\ll w\ll z$ with
$y,z\in U'$, the concatenated curve from $y$ to $z$ through $w$ lies in $U$, so $w\in U$.

\emph{Irreflexivity.} If $x\ll x$ along $\gamma$, then $\gamma$ lies in $B(x,r)$. With $\xi$ and $\kappa$ from
Lemma~\ref{lem:C2} applied to $\widetilde C$, the number $0=\ip{\xi}{\int\gamma'}$ is at least $\kappa$ times the
length of $\gamma$, which is positive. This is a contradiction.

\emph{Openness.} Let $y\ll z$ along $\gamma$, and let $u=\gamma'(0+)\in\inter C_y$. By Lemma~\ref{lem:C1}(a),
Lemma~\ref{lem:C3} and \ref{R1} there is $r'>0$ such that $B(u,r')\subset\inter C_p$ for all $p\in B(y,r')$. Fix $s>0$
so small that $|(\gamma(s)-y)/s-u|<r'/2$ and $s(|u|+r')<r'/2$. If $|y'-y|<sr'/2$, then $(\gamma(s)-y')/s$ lies in
$B(u,r')$ and the segment from $y'$ to $\gamma(s)$ lies in $B(y,r')$. Its derivative $\gamma(s)-y'$ is a positive
multiple of a vector of $B(u,r')$, hence lies in $\inter C_p$ at each of its points $p$. So $y'\ll\gamma(s)\ll z$. The
same argument applies at the other end. So $y'\ll z'$ for all $(y',z')$ near $(y,z)$.
\end{proof}

\begin{remark}[what exactly is needed for a cone field]\label{rem:conefield}
For the chronological relation, \ref{R4} at $x$ is \emph{equivalent} to strong causality at $x$. One direction is in
the proof of Proposition~\ref{prop:conefield}. For the other, given $U$, take $U'\subset U$ from \ref{R4}. If a
timelike curve has end points $y,z\in U'$, every interior point $w$ of it satisfies $y\ll w\ll z$, so $w\in U$. Without
strong causality \ref{R3}(b) can fail as well: a timelike curve from $y$ to $z$ may leave a neighbourhood of $x$ and
return, and then $z-y$ need not be nearly in $C_x$. So the chronological relation of a continuous cone field satisfies
\ref{R3} and \ref{R4} exactly when strong causality is added, and \ref{R3}(a) always holds.

For Theorem~\ref{thm:smooth} it is enough that \ref{R3} and \ref{R4} hold at Lebesgue-almost every $x$, so strong
causality may fail on a Lebesgue-null set. In that case $\ll$ is still irreflexive. Indeed the set $\{x:x\ll x\}$ is
open, because the proof of openness above does not use strong causality. Strong causality fails at each point of this
set, by the proof of irreflexivity above. So if strong causality fails only on a Lebesgue-null set, then
$\{x:x\ll x\}$ is an open null set, and it is empty.
\end{remark}

\subsection{Convergence of the sample laws under blow-up}

\begin{lemma}[abstract convergence]\label{lem:abstract}
Let $J$ be a bounded measurable subset of $\R^n$ with $|J|>0$ and let $r:J\times J\to\{0,1\}$ be measurable. For each
$k$ let $J_k$ be a measurable subset of $\R^n$, $f_k$ a probability density vanishing outside $J_k$, and
$r_k:J_k\times J_k\to\{0,1\}$ measurable. Assume
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{L1} $f_k\to f:=\one_J/|J|$ in $L^1(\R^n)$;
\item\label{L2} for Lebesgue-almost every $(w,w')\in J\times J$, for all large $k$, $w$ and $w'$ lie in $J_k$ and
$r_k(w,w')=r(w,w')$.
\end{enumerate}
Then for every $m$ the law of the array $(r_k(W_i,W_j))_{i\ne j}$, with $W_1,\dots,W_m$ independent with density $f_k$,
converges to the law of $(r(W_i,W_j))_{i\ne j}$, with $W_1,\dots,W_m$ independent and uniform in $J$.
\end{lemma}

\begin{proof}
Let $F_k$ and $F$ be the $m$-fold product densities. Then $\|F_k-F\|_1\le m\|f_k-f\|_1\to0$. Fix a pattern
$a\in\{0,1\}^{m(m-1)}$, let
\[
G_k(w)=\one\{w\in J_k^m\text{ and }r_k(w_i,w_j)=a_{ij}\text{ for all }i\ne j\},
\]
and define $G$ likewise on $J^m$. The probabilities of the pattern are $P_k=\int G_kF_k$ and $P=\int GF$. Then
\[
|P_k-P|\le\|F_k-F\|_1+\Bigl|\int(G_k-G)F\Bigr| .
\]
By \ref{L2}, $G_k\to G$ at almost every point of $J^m$, because the set of $w\in J^m$ with some exceptional pair
$(w_i,w_j)$ is null by Fubini's theorem. Since $F$ lives on $J^m$, the last term tends to $0$ by dominated convergence.
\end{proof}

\begin{lemma}[blow-up]\label{lem:blowup}
Let $(X,(C_x),<,\mu)$ satisfy \ref{R1}, \ref{R2} and \ref{R5}, and let $x$ be a point at which \ref{R3} and \ref{R4}
hold. Let $v\in\inter C_x$, and let $y_k\to x$, $y_k\ne x$, with $(y_k-x)/|y_k-x|\to v/|v|$. Put $t_k=|y_k-x|/|v|$.
Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item for all large $k$, $x<y_k$ and $V(x,y_k)>0$; moreover $V(x,y_k)=t_k^n\bigl(\rho(x)|I_{C_x}(0,v)|+o(1)\bigr)$;
\item there is $R$ such that $(x,y_k)\subset B(x,Rt_k)$ for all large $k$;
\item for every $m$, $\Lw_m(x,y_k)\to\Lambda^m(C_x,v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $C=C_x$, $v_k=(y_k-x)/t_k\to v$, $S_k(z)=(z-x)/t_k$, $J=I_C(0,v)$ and $J_k=S_k((x,y_k))$. The set $J$ is open,
convex, bounded (Lemma~\ref{lem:C2}) and non-empty. Its closure is $C\cap(v-C)$ and its boundary is Lebesgue-null.

\emph{Proof that $x<y_k$.} By Lemma~\ref{lem:C1}(a) there are $\varepsilon,r$ with $B(v,r)\subset C^{-\varepsilon}$. For
large $k$, $v_k\in B(v,r)$, so $y_k-x=t_kv_k\in C^{-\varepsilon}\setminus\{0\}$, and $y_k$ lies in the neighbourhood $U$
of \ref{R3} for this $\varepsilon$. So $x<y_k$.

\emph{Part \textup{(b)} and boundedness.} Let $\xi,\kappa,\eta_0$ be as in Lemma~\ref{lem:C2} for $C$. Let $U_0$ be the
neighbourhood of \ref{R3} for $\varepsilon=\eta_0$, and let $B(x,r_0)\subset U_0$. By \ref{R4} there is $r_1\le r_0$
such that $y,z\in B(x,r_1)$ and $y<w<z$ imply $w\in B(x,r_0)$. For large $k$, $y_k\in B(x,r_1)$. Then $x$ and $y_k$ lie
in $U_0$, every $w'\in(x,y_k)$ lies in $U_0$, and \ref{R3}(b) gives $w'-x\in C^{+\eta_0}$ and $y_k-w'\in C^{+\eta_0}$.
By Lemma~\ref{lem:C2}, $|w'-x|\le|y_k-x|/\kappa$. So (b) holds with $R=(|v|+1)/\kappa$, and $J_k\subset Q$, where $Q$ is
the closed ball of radius $R$ about $0$.

\emph{Points of $J$ are eventually in $J_k$.} Let $w\in J$. Then $w\in\inter C$ and $v-w\in\inter C$. By
Lemma~\ref{lem:C1}(a) there are $\varepsilon,r>0$ with $B(w,r)\cup B(v-w,r)\subset C^{-\varepsilon}$. Let $U$ be the
neighbourhood of \ref{R3} for $\varepsilon$. For large $k$ the points $x$, $x+t_kw$ and $y_k$ lie in $U$, and
$v_k-w\in B(v-w,r)$. By \ref{R3}(a), $x<x+t_kw<y_k$, that is, $w\in J_k$.

\emph{Points outside the closure of $J$ are eventually outside $J_k$.} Let $w\notin C\cap(v-C)$.

Suppose first that $w\notin C$. By Lemma~\ref{lem:C1}(b) there is $\varepsilon$ with $w\notin C^{+\varepsilon}$. Let $U$
be the neighbourhood of \ref{R3} for $\varepsilon$. For large $k$, $x+t_kw\in U$. If $w\in J_k$ then $x<x+t_kw$, so
$t_kw\in C^{+\varepsilon}$ by \ref{R3}(b). This is a contradiction.

Suppose next that $v-w\notin C$. By Lemma~\ref{lem:C1}(b) there are $\varepsilon,r$ with $B(v-w,r)$ disjoint from
$C^{+\varepsilon}$. For large $k$, $v_k-w\in B(v-w,r)$ and $x+t_kw,y_k\in U$, where $U$ is the neighbourhood of
\ref{R3} for this $\varepsilon$. If $w\in J_k$ then $x+t_kw<y_k$, so $t_k(v_k-w)\in C^{+\varepsilon}$. This is a
contradiction.

Hence $\one_{J_k}\to\one_J$ at every point off the null set $\partial J$.

\emph{Relations.} For $w,w'\in J_k$ put $r_k(w,w')=\one\{x+t_kw<x+t_kw'\}$, and put
$r(w,w')=\one\{w'-w\in\inter C\}$. Let $w,w'\in J$ with $w'-w\notin\partial C$. If $w'-w\in\inter C$, then
Lemma~\ref{lem:C1}(a) and \ref{R3}(a) give $r_k(w,w')=1$ for large $k$. If $w'-w\notin C$, then Lemma~\ref{lem:C1}(b)
and \ref{R3}(b) give $r_k(w,w')=0$ for large $k$. The set of pairs with $w'-w\in\partial C$ is null, by Fubini's theorem
and because the boundary of a convex set is null. So hypothesis \ref{L2} of Lemma~\ref{lem:abstract} holds.

\emph{Densities.} The law of $S_k(Z)$, with $Z$ distributed as $\mu(\,\cdot\mid(x,y_k))$, has density
\[
f_k(w)=\one_{J_k}(w)\,\rho(x+t_kw)/Z_k,\qquad Z_k=\int_{J_k}\rho(x+t_kw)\,\dd w,
\]
and $V(x,y_k)=t_k^nZ_k$. For large $k$, $x+t_kQ\subset X$, and $\rho(x+t_kw)\to\rho(x)$ uniformly on $Q$. So
$\one_{J_k}\rho(x+t_k\,\cdot)\to\rho(x)\one_J$ almost everywhere, dominated by $(\rho(x)+1)\one_Q$. Hence the
convergence holds in $L^1$, and $Z_k\to\rho(x)|J|>0$. This gives (a) and hypothesis \ref{L1} of
Lemma~\ref{lem:abstract}.

\emph{Part \textup{(c)}.} The order on $m$ samples $Z_1,\dots,Z_m$ from $(x,y_k)$ is the array $(r_k(W_i,W_j))$ with
$W_i=S_k(Z_i)$. Lemma~\ref{lem:abstract} gives convergence to the array of uniform points of $J$ with relation $r$,
whose law is $\Lambda^m(C,v)$.
\end{proof}

\begin{lemma}[continuity of the flat law]\label{lem:flatcont}
If $C_k\to C$ for $d$ and $v_k\to v\in\inter C$, then $v_k\in\inter C_k$ for large $k$ and
$\Lambda^m(C_k,v_k)\to\Lambda^m(C,v)$ for every $m$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:C1}(a) and Lemma~\ref{lem:C3}(b), $v_k\in\inter C_k$ for large $k$. Apply Lemma~\ref{lem:abstract}
with $J=I_C(0,v)$, $J_k=I_{C_k}(0,v_k)$, $f_k$ the uniform density on $J_k$, $r_k(w,w')=\one\{w'-w\in\inter C_k\}$ and
$r(w,w')=\one\{w'-w\in\inter C\}$. By Lemmas~\ref{lem:C1} and~\ref{lem:C3}, a vector in $\inter C$ lies in
$\inter C_k$ for large $k$, and a vector outside $C$ lies outside $C_k$ for large $k$; both hold uniformly on a small
ball around the vector. So $\one_{J_k}\to\one_J$ off $\partial J$, and $r_k\to r$ off the null set
$\{w'-w\in\partial C\}$. By Lemma~\ref{lem:C3}(a) and Lemma~\ref{lem:C2}, the sets $J_k$ lie in a fixed ball for large
$k$. Dominated convergence gives $|J_k|\to|J|$ and hypothesis \ref{L1}, and hypothesis \ref{L2} holds.
\end{proof}

\subsection{Two theorems of Vignali}

We use two results of \cite{Vignali}, a preprint whose Section~1.5 states that its Theorems 1.3, 1.4 and 1.5 and its
Corollary~1.6 are proved in Lean~4. The standing convention of that paper (p.~2) is: ``Let $K\subset\R^m$, $m\ge1$, be a
closed convex cone with nonempty interior that contains no line. In this paper a cone always has these properties. We
write $x<y$ if $y-x\in\inter K$, $x\le y$ if $y-x\in K$, and, for $x<y$, we call $I(x,y)=\{z:x<z<y\}$ an open
interval.'' The law of an interval is defined as follows: ``Take $n$ independent uniform points in $I(x,y)$. The order
$<$ induces a random partial order on their labels $1,\dots,n$. [\dots] We call the sequence of the laws of these
random orders, for $n=1,2,\dots$, the law of $I(x,y)$.'' A cone is homogeneous if ``the group $\Aut(K)$ of linear
bijections $g$ with $gK=K$ acts transitively on $\inter K$'' (p.~2). The two results are the following.

\begin{quote}
\textbf{Theorem 1.4 (Reconstruction)} \cite{Vignali}\textbf{.} Let $K\subset\R^m$ and $K'\subset\R^{m'}$ be cones, and
let $I(x,y)$ and $I(x',y')$ be open intervals for the orders of $K$ and $K'$. If they have the same law, then $m=m'$ and
there is an affine bijection $A:\R^m\to\R^m$ such that $A(x)=x'$, $A(y)=y'$, $A(I(x,y))=I(x',y')$ and the linear part
$B$ of $A$ satisfies $BK=K'$.
\end{quote}

\begin{quote}
\textbf{Corollary 1.6} \cite{Vignali}\textbf{.} A cone is homogeneous if and only if all its open intervals have the
same law.
\end{quote}

These are the only external inputs of Theorem~\ref{thm:smooth}. Our cones, flat order and flat law are exactly those of
\cite{Vignali}.

\subsection{The theorem}

\begin{theorem}\label{thm:smooth}
Let $(X,(C_x),<,\mu)$ be a regular space, so that \ref{R1}--\ref{R5} hold, and suppose that it satisfies \ref{S2} with
laws $D=(D_m)$. Then there is a homogeneous cone $K$ in $\R^n$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{sm1} for every $x\in X$ there is a linear bijection $g_x$ of $\R^n$ with $C_x=g_xK$; in particular every
$C_x$ is homogeneous and all tangent cones are linearly isomorphic;
\item\label{sm2} $D_m=\Lambda^m(K,e)$ for every $m$ and every $e\in\inter K$, so $D$ is the law of $K$;
\item\label{sm3} conditions \ref{S1} and \ref{S3} and Axiom~\AxP\ hold. So $(X,<,\mu)$ is a self-similar space that
satisfies Axiom~\AxP, and its law is the law of a homogeneous cone.
\end{enumerate}
The same conclusions hold if \ref{R3} and \ref{R4} are assumed only at the points $x$ of a subset of $X$ of full
Lebesgue measure.
\end{theorem}

\begin{proof}
Let $X_0$ be the set of points where \ref{R3} and \ref{R4} hold. It is all of $X$, or a set of full measure.

\emph{Step 0: condition \ref{S1}.} Fix $x\in X_0$ and $v\in\inter C_x$. By Lemma~\ref{lem:blowup}(a) applied to any
sequence, $x<y$ and $V(x,y)>0$ for all $y=x+tv'$ with $t$ small and $v'$ near $v$. More is true and is needed. Take
$\varepsilon,r$ with $B(v,2r)\subset C_x^{-\varepsilon}$ (Lemma~\ref{lem:C1}(a)), let $U$ be the neighbourhood of
\ref{R3} for $\varepsilon$, and take $t$ so small that $B(x,t(|v|+2r))\subset U$. For $x'\in B(x,tr/2)$ and
$y'\in B(x+tv,tr/2)$ we have $y'-x'\in tB(v,r)\subset C_x^{-\varepsilon}$, so $x'<y'$. Every $w\in B(x+tv/2,tr/4)$
satisfies $w-x'\in tB(v/2,3r/4)\subset C_x^{-\varepsilon}$ and $y'-w\in tB(v/2,3r/4)$, so $x'<w<y'$. Thus $(x',y')$
contains a ball and $V(x',y')>0$, for an open set of pairs $(x',y')$. An open non-empty subset of $X\times X$ has
positive $\mu\times\mu$-measure by \ref{R5}. This is \ref{S1}.

\emph{Step 1: good base points.} Let $N$ be the Borel null set in the precise form of \ref{S2}. By Fubini's theorem
there is a set $X_1$ of full $\mu$-measure such that for $x\in X_1$ the section $N_x=\{y:(x,y)\in N\}$ is $\mu$-null.
By \ref{R5}, $X_1$ has full Lebesgue measure and $N_x$ is Lebesgue-null. Let $X_2=X_0\cap X_1$. It has full Lebesgue
measure, hence it is dense in $X$.

\emph{Step 2: $D$ is the flat law at every good point, in every direction.} Let $x\in X_2$ and $v\in\inter C_x$. For
$k\ge1$ the set
\[
O_k=\Bigl\{y\in X:\ 0<|y-x|<\tfrac1k,\ \Bigl|\frac{y-x}{|y-x|}-\frac{v}{|v|}\Bigr|<\tfrac1k\Bigr\}
\]
is open and non-empty, so it is not contained in $N_x$. Choose $y_k\in O_k\setminus N_x$. Then $y_k\to x$ with
directions tending to $v/|v|$. By Lemma~\ref{lem:blowup}(a), for large $k$ we have $x<y_k$ and $V(x,y_k)>0$. Since
$(x,y_k)\notin N$, $\Lw_m(x,y_k)=D_m$. By Lemma~\ref{lem:blowup}(c), $\Lw_m(x,y_k)\to\Lambda^m(C_x,v)$. Hence
\begin{equation}\label{eq:flatlaw}
D_m=\Lambda^m(C_x,v)\qquad\text{for all }m,\text{ all }x\in X_2\text{ and all }v\in\inter C_x .
\end{equation}
This step uses only almost every interval: the exceptional pairs are avoided by the choice of $y_k$.

\emph{Step 3: all points.} Let $x\in X$ and $v\in\inter C_x$. Take $x_k\in X_2$ with $x_k\to x$. By \ref{R1},
$C_{x_k}\to C_x$. By Lemma~\ref{lem:flatcont}, $v\in\inter C_{x_k}$ for large $k$ and
$D_m=\Lambda^m(C_{x_k},v)\to\Lambda^m(C_x,v)$. So \eqref{eq:flatlaw} holds for all $x\in X$.

\emph{Step 4: Vignali's theorems.} Fix $x$. Every open interval $I_{C_x}(p,q)$ is a translate of $I_{C_x}(0,q-p)$, and
translations preserve the order and the uniform law. By \eqref{eq:flatlaw} all open intervals of the cone $C_x$ have the
same law $D$. By \cite[Corollary~1.6]{Vignali}, $C_x$ is homogeneous. Now fix $x_*\in X$, put $K=C_{x_*}$, and let
$x\in X$, $v\in\inter C_x$ and $e\in\inter K$. The intervals $I_K(0,e)$ and $I_{C_x}(0,v)$ have the same law $D$, so by
\cite[Theorem~1.4]{Vignali} there is a linear bijection $B$ with $BK=C_x$. This proves \ref{sm1} and \ref{sm2}.

\emph{Step 5: condition \ref{S3} and Axiom~\AxP.} Let $I=I_K(0,e)$ with uniform law $\nu$.

For \ref{S3}, the set $\{(p,q)\in I\times I:q-p\in\inter K\}$ is open and non-empty, since it contains $(se,(1-s)e)$ for
small $s>0$. So $D_2$ gives positive probability to a comparable pair.

For Axiom~\AxP, write $\mathrm{past}(p)=\{z\in I:z<_Kp\}$. Under $D_m$ the probability that the points $1$ and $2$ are
incomparable while every other point below $1$ is also below $2$ equals the integral over incomparable pairs $(p,q)$ of
$(1-\nu(\mathrm{past}(p)\setminus\mathrm{past}(q)))^{m-2}$. As $m\to\infty$ it decreases to
\[
\nu\times\nu\bigl\{(p,q)\text{ incomparable}:\ \nu(\mathrm{past}(p)\setminus\mathrm{past}(q))=0\bigr\}.
\]
Let $(p,q)$ be incomparable with $q-p\notin\partial K$; almost every incomparable pair has this property. Then
$q-p\notin K$. Take $u\in\inter K$. For small $s>0$ the point $z=p-su$ lies in $I$, because $I$ is open. Also $z<_Kp$,
and $q-z=q-p+su$ is not in $K$, because the complement of $K$ is open. The same holds for all $z'$ near $z$. So
$\mathrm{past}(p)\setminus\mathrm{past}(q)$ contains a non-empty open set and has positive measure. Hence the limit is
$0$. The statement for futures follows by applying this to the order-reversing, measure-preserving map $z\mapsto e-z$
of $I$.
\end{proof}

\begin{remark}[the role of each hypothesis]\label{rem:roles}
Condition \ref{R3}(a) makes points of the flat interval belong to the blown-up interval and gives the positive
relations. Condition \ref{R3}(b) gives the negative relations and excludes nearby points outside the flat interval.
Condition \ref{R4} excludes far points. Condition \ref{R5} makes the rescaled measures converge to the uniform law. The
continuity of $x\mapsto C_x$ in \ref{R1} is used only in Step~3 and in Proposition~\ref{prop:conefield}. The openness of
$X$ in \ref{R1} is also used in Lemma~\ref{lem:blowup}, where we need $x+t_kw\in X$ and $x+t_kQ\subset X$, and in
Steps~0 and~2. Without the continuity in \ref{R1} the proof still gives \ref{sm1} and \ref{sm2} for almost every $x$. It
is enough that almost every interval has the law $D$ (Steps~1 to~3), and the density need not be continuous, as the next
theorem shows.
\end{remark}

\subsection{Rough measures}

We now replace \ref{R5} by the following weaker condition.
\begin{enumerate}[label=\textup{(R5$'$)},leftmargin=3.2em]
\item\label{R5p} $\mu=\rho\Leb+\mu_s$ is a Borel probability measure on $X$, with $\rho\ge0$ in $L^1(X)$, $\mu_s$
singular with respect to Lebesgue measure, and $\Leb\{\rho>0\}>0$.
\end{enumerate}
Let $X_\rho$ be the set of $x\in X$ such that $\Leb(B(x,r)\cap\{\rho>0\})>0$ for every $r>0$.

\begin{theorem}\label{thm:smoothrough}
Let $(X,(C_x),<,\mu)$ satisfy \ref{R1}--\ref{R4}, \ref{R5p} and \ref{S2}. Then the conclusions \ref{sm1}, \ref{sm2} and
\ref{sm3} of Theorem~\ref{thm:smooth} hold, with ``every $x\in X$'' replaced by ``every $x\in X_\rho$''.
\end{theorem}

In particular, for the flat order of a cone $K$ on $\R^n$ and an arbitrary Borel probability measure $\mu$ that is not
singular with respect to Lebesgue measure, self-similarity forces $K$ to be homogeneous and $D$ to be its law. So a
self-similar space that lives on a flat cone order and whose law is not the law of a homogeneous cone must carry a
measure that is singular with respect to Lebesgue measure.

\begin{proof}[Proof of Theorem~\ref{thm:smoothrough}]
We give the changes to the proof of Theorem~\ref{thm:smooth}. Let $X_3$ be the set of $x$ with $\rho(x)>0$ such that
\[
\frac1{r^n}\int_{B(x,r)}|\rho-\rho(x)|\to0\qquad\text{and}\qquad\frac{\mu_s(B(x,r))}{r^n}\to0\qquad\text{as }r\to0 .
\]
By the Lebesgue differentiation theorem and the theorem that a Borel measure singular with respect to Lebesgue measure
has derivative $0$ Lebesgue-almost everywhere \cite[Theorems 7.7 and 7.14]{Rudin}, $X_3$ has full Lebesgue measure in
$\{\rho>0\}$.

\emph{Lemma~\ref{lem:blowup} at $x\in X_3\cap X_0$.} The proof of $x<y_k$, of part (b), of the convergence
$\one_{J_k}\to\one_J$ and of the relations does not involve $\mu$. For the measure, let $\mu'_k$ be the probability
measure with density proportional to $\rho(x)\one_{(x,y_k)}$. Since $(x,y_k)\subset B(x,Rt_k)$, the number
$\mu((x,y_k)\cap A)$ differs from $\rho(x)\Leb((x,y_k)\cap A)$ by at most
\[
\int_{B(x,Rt_k)}|\rho-\rho(x)|+\mu_s(B(x,Rt_k))=o(t_k^n),
\]
uniformly in $A$, while $\rho(x)\Leb((x,y_k))=t_k^n\rho(x)(|J|+o(1))$. So the total variation distance between
$\mu(\,\cdot\mid(x,y_k))$ and $\mu'_k$ tends to $0$, and so does the distance between the $m$-point laws. For $\mu'_k$
the proof of Lemma~\ref{lem:blowup}(c) applies with constant density. So Lemma~\ref{lem:blowup} holds at $x$.

\emph{Step 0.} The set of pairs constructed there, with $x'$ and $y'$ both restricted to $\{\rho>0\}$, has positive
$\mu\times\mu$-measure when $x\in X_0$ is a Lebesgue density point of $\{\rho>0\}$ and $t$ is small. For these pairs
$V(x',y')>0$: the interval $(x',y')$ contains the ball $B(x+tv/2,tr/4)$, whose Lebesgue measure is a fixed fraction of
that of $B(x,t(|v|+r))$, so for small $t$ it meets $\{\rho>0\}$ in a set of positive Lebesgue measure, on which
$\mu\ge\rho\Leb$ is positive.

\emph{Steps 1 and 2.} The set $X_1$ has full $\mu$-measure, hence Lebesgue-almost every point of $\{\rho>0\}$ lies in
$X_1$, and for such $x$ the section $N_x$ is null for $\rho\Leb$. Let $x\in X_0\cap X_1\cap X_3$. The truncated open cone
$O_k$ satisfies $\Leb(O_k\cap B(x,r))\ge c_kr^n$ for small $r$, with some $c_k>0$, and $x$ is a density point of
$\{\rho>0\}$. So $O_k\cap\{\rho>0\}$ has positive Lebesgue measure and is not contained in $N_x$. Choose $y_k$ in
$(O_k\cap\{\rho>0\})\setminus N_x$. The rest of Step~2 is unchanged and gives \eqref{eq:flatlaw} for Lebesgue-almost
every $x\in\{\rho>0\}$.

\emph{Step 3.} Every $x\in X_\rho$ is a limit of such points.

\emph{Steps 4 and 5.} These are unchanged.
\end{proof}

\begin{remark}[locality]\label{rem:locality}
We do not prove Theorem~\ref{thm:smooth} without the locality condition \ref{R4}. This condition is used once, in
Lemma~\ref{lem:blowup}(b). Without it an interval $(x,y_k)$ may contain a set $F_k$ of points far from $x$, and the
proof needs $\mu(F_k)=o(t_k^n)$.

The conclusion of Lemma~\ref{lem:blowup} can then fail at single points. For example, let $X=U\cup W$ be the union of
two disjoint open sets, each with the flat order of $K$, and let $p$ be a point of $U$. For $u\in U$ and $w\in W$ put
$u<w$ if and only if $u<_Kp$, and $w<u$ if and only if $p<_Ku$. This is a strict partial order. Conditions
\ref{R1}--\ref{R3} and \ref{R5} hold everywhere, and \ref{R4} fails exactly at $p$: every interval $(y,z)$ with
$y<_Kp<_Kz$ contains all of $W$, so small intervals around $p$ carry the fixed mass $\mu(W)$ and the blow-up at $p$
does not converge to the flat law. The example shows only that the blow-up step can fail at a point. It is not
offered as a counterexample to the theorem without \ref{R4}: for $n=1$ the order is total and the space has the chain
law, in agreement with the theorem, and for $n\ge2$ we have not determined whether such a space can be self-similar.

We know of no space satisfying \ref{R1}--\ref{R3} and \ref{R5} that is self-similar and violates the conclusion of
Theorem~\ref{thm:smooth}. Whether \ref{R4} can be dropped is open. What we prove is the theorem with hypotheses
\ref{R1}--\ref{R5}, or with \ref{R5p} in place of \ref{R5}, where \ref{R3} and \ref{R4} may hold only almost everywhere.
\end{remark}
% ---- end sec-smooth.tex ----
% ---- begin sec-open.tex ----
\section{Open problems and numerical tests}\label{sec:open}

\subsection{The conjecture}

\begin{conjecture}\label{conj:BO}
Let $(X,<,\mu)$ be a self-similar space that satisfies Axiom~\AxP. Then its law is the law of a homogeneous convex
cone.
\end{conjecture}

Axiom~\AxP\ cannot be dropped: the minimal spaces of \cite{BB} are self-similar, have every real dimension greater than
$1$, and are not cone orders, because every sample of a minimal space is an interval order and an order given by a
cone in $\R^n$, $n\ge2$, contains two disjoint two-element chains with positive probability. The conjecture holds in
the plane (Theorem~\ref{thm:plane}, where the axiom is not needed) and in the smooth case
(Theorem~\ref{thm:smooth}). In support of it in general: a self-similar space with Axiom~\AxP\ has no series and no
parallel decomposition (Theorems~\ref{thm:cut} and~\ref{thm:directed}); dimension one forces the chain
(Theorem~\ref{thm:clock}); the volumes of the past and of the future of a random point have the same law and satisfy
the two-sided factorisation of Lemma~\ref{lem:factor}, as in a cone; and every generator of non-cone examples on the
list of \cite{BB} violates the axiom. We found no evidence against it.

A proof along the lines of Section~\ref{sec:smooth} needs a space on which a blow-up can be performed. On the
canonical model $M$ of Theorem~\ref{thm:model}, with measure $\lambda$, the function
\[
\delta(p,q)=\lambda\bigl(\operatorname{past}(p)\,\triangle\,\operatorname{past}(q)\bigr)
+\lambda\bigl(\operatorname{fut}(p)\,\triangle\,\operatorname{fut}(q)\bigr)
\]
is a separable metric off a null set. Our attempt stops at the following four statements, none of which is proved.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.6em]
\item \emph{Hereditary twin-freeness.} A typical interval $J$ of $M$ is again twin-free (Question~\ref{q:hereditary});
in quantitative form, $\delta_M(p,q)\le C(J)\,\delta_J(p,q)^{\theta}$ for $p,q$ in the middle of $J$.
\item \emph{Finite-dimensional metric structure.} $(M,\delta,\lambda)$ is locally compact off a null set and doubling,
and the similarities between typical intervals have continuous versions.
\item \emph{Blow-up.} Given (A) and (B), the blow-ups of $M$ at almost every point converge, as ordered metric measure
spaces, to a Carnot group with a left-invariant order given by an open semigroup that is invariant under the
dilations, with Haar measure, and the limit has the law $D$.
\item \emph{No non-abelian tangents.} In a non-abelian Carnot group, the intervals of the order given by a
dilation-invariant open semigroup with bounded intervals do not all have the same law.
\end{enumerate}
Given (A) to (D), the tangent is a vector space with an open convex cone, by Remark~\ref{rem:semigroups} below,
Corollary~1.6 of \cite{Vignali} makes the cone homogeneous, and $D$ is its law. The first point at which a proof from
the axioms stops is (A) together with (B): Theorem~\ref{thm:clock} controls chains, but nothing in
Section~\ref{sec:structure} bounds the set of points unrelated to a given chain. The minimal space and the cube of the
same dimension differ in exactly this respect.

A more modest question, which Theorem~\ref{thm:plane} answers in the plane, is Question~\ref{q:integer}: is the
dimension $d$ of a self-similar space with Axiom~\AxP\ always an integer? One such space with $d=5/2$ would disprove
Conjecture~\ref{conj:BO}.

\subsection{The plane}

Two statements separate Corollary~\ref{cor:boxplanar} from a classification of the reduced box-spaces of order
dimension at most two as $[0,1]$ and $[0,1]^2$, and neither is proved here.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item A box-space whose finite samples all have order dimension at most two has a planar representation.
\item A reduced box-space is determined up to isomorphism by its sample laws.
\end{enumerate}
For (a), a natural route is through limits of permutations: each finite sample has a realiser by two linear orders,
and a limit of the corresponding permutations along a subsequence is a measure on the square with uniform marginals.
We have not carried this out. The next case beyond the plane is $\R^3$, with the product order or with the order of
the light cone in $2+1$ dimensions, and an arbitrary measure. If the measure has a non-zero absolutely continuous
part, Theorem~\ref{thm:smoothrough} applies. For singular measures the proof of Theorem~\ref{thm:plane} does not
extend, because one chain no longer divides an interval into cells whose measures are forced: around a chain there is
now a circle of spacelike directions, and the volumes of intervals between points of the chain do not see it.

\subsection{Candidates tested}

Table~\ref{tab:cand} lists spaces outside the scope of Theorems~\ref{thm:plane} and~\ref{thm:smooth} that we tested
as possible counterexamples to Conjecture~\ref{conj:BO}. For each, independent points were drawn from the measure
restricted to several very different intervals and cut into independent triples; the five order patterns of a triple
were compared between intervals by a $\chi^2$ test with four degrees of freedom, with $10^5$ triples per interval
($5\cdot10^4$ for the last row). Condition~\ref{S2} requires the pattern frequencies to agree. These are numerical
tests and not proofs; the samplers were not audited line by line. The program and its output are in the ancillary
files.

\begin{table}[ht]
\centering\small
\begin{tabular}{p{0.60\textwidth}p{0.32\textwidth}}
\hline
space & result for \ref{S2}\\
\hline
control: Minkowski plane, Lebesgue measure & same ($p=0.81$)\\
control: product of two Cantor measures, product order & same ($p=0.35$, $0.28$)\\
non-convex semigroup $t'-t>|x'-x|^{1/2}$ in $\R^2$ & different ($\chi^2=998$, $35352$)\\
Lorentzian cone over the $2$-adic integers, Lebesgue times Haar & different ($\chi^2>12000$)\\
lexicographic power of a three-element poset & different ($\chi^2=1293$, $7916$)\\
Sierpi\'nski-type self-similar measure on $\R^2$, product order & different ($\chi^2=750$ to $3690$)\\
density $2(1+x+y)^{-3}$ on the quadrant, product order & different ($\chi^2>3500$)\\
Lebesgue $\times$ Lebesgue $\times$ Cantor in Minkowski space of dimension $1+2$ & different ($\chi^2=399$, $5783$)\\
Lorentzian cone over the Heisenberg group, Haar measure & different ($\chi^2=84$, $7240$)\\
semigroup $\{x,y>0,\ |z|<xy\}$ in the Heisenberg group, Haar measure & different ($\chi^2=5818$, $4314$)\\
\hline
\end{tabular}
\caption{Candidate counterexamples and two controls. ``Same'': the pattern frequencies of the intervals compared are
statistically indistinguishable. A rerun with another random seed gave the same verdict in every row.}\label{tab:cand}
\end{table}

A second program tested ten measures in the plane against Theorem~\ref{thm:plane}, comparing the probability that two
random points of a rectangle are comparable across three rectangles of very different mass. The uniform measure on the
square and the product of two Cantor measures gave $1/2$ on all three, and the diagonal gave $1$. Two parallel
increasing curves, a mixture of the diagonal and the uniform measure, the density proportional to $|x-y|^{-1/2}$, a
Mallows permuton, a fractal copula and a series-parallel tree measure all failed, by $9$ to $24$ standard errors, as
the theorem requires.

\begin{remark}\label{rem:semigroups}
Two families of candidates are excluded by short arguments. \emph{(i) Discrete scale invariance in $\R^n$.} Let
$S\subset\R^n$ be an open additive semigroup with $\lambda S=S$ for one $\lambda>1$. Then $S$ is an open convex cone.
Indeed $nS\subset S$ for integers $n\ge1$ and $\lambda^{-k}S=S$, so $cS\subset S$ for every $c$ in the dense set
$\{n\lambda^{-k}\}$. If $s\in S$ and $s+B(0,r)\subset S$, then for real $t>0$ choose such a $c$ with $|t-c|\,|s|<cr$;
then $ts\in c\,(s+B(0,r))\subset S$. So $S$ is invariant under all dilations, and with $S+S\subset S$ it is convex.
\emph{(ii) $p$-adic vector spaces.} A non-empty open sub-semigroup $S$ of $(\mathbb{Q}_p^n,+)$ contains a coset
$s+p^k\mathbb{Z}_p^n$, hence $ns+p^k\mathbb{Z}_p^n$ for all $n\ge1$, hence, for $n=p^j$ with $j$ large, the subgroup
$p^k\mathbb{Z}_p^n$ and the point $0$. So the relation $y-x\in S$ is never a strict partial order.
\end{remark}
% ---- end sec-open.tex ----
% ---- begin sec-status.tex ----
\section{How the proofs were produced and checked}\label{sec:status}

AI systems found, wrote and refereed the proofs in this paper. No human expert has read them, and nothing here is
checked by a proof assistant.

The work was done on 2 January 2027 in two separate attempts by AI systems, each with the full text of \cite{BB}. One
attempt addressed Conjecture~\ref{conj:BO} in general; it did not prove it, and produced Sections~\ref{sec:structure}
and~\ref{sec:smooth} and the four open statements of Section~\ref{sec:open}. The other addressed the plane and produced
Section~\ref{sec:plane}. Each write-up was then read line by line by a second AI system, which re-derived the
statements and constants and found no error. Each was then given to a further AI system as a bare text, with no
account of the earlier checks and with the instruction to look for a counterexample before reading the proof.

For Sections~\ref{sec:structure} and~\ref{sec:smooth} this referee reported no error and three gaps. The chain
constant in Theorem~\ref{thm:clock} was quoted from \cite{BB} without a proof for sample laws; the regularisation step
in the proof of Theorem~\ref{thm:model} used the inside of a proof in \cite{Janson} instead of its statement; and two
items of Theorem~\ref{thm:model} were missing a step. The referee supplied a repair for each, and the proofs in this
paper are the repaired ones. Nine smaller points were corrected, among them one false side remark.

For Section~\ref{sec:plane} the referee reported no error and no gap. Before reading the proof it tried fifteen
families of measures as counterexamples, by hand and by simulation: graphs of interval maps, products with singular
factors, self-similar cascades, densities on triangles and on other regions, mixtures and degenerate supports. Each
either has the chain law or the square law or fails the hypothesis. It then re-derived
Lemmas~\ref{lem:every} to~\ref{lem:acsquare}, the proof of Theorem~\ref{thm:plane} and
Corollaries~\ref{cor:dimonetwo} and~\ref{cor:structure}, and checked the cell identity of Lemma~\ref{lem:cells}
numerically on the uniform square and on the measure with density proportional to $|x-y|^{-1/2}$, which has the cells
that Lemma~\ref{lem:coords} predicts for $d=3/2$ and is not self-similar. It listed five places where the wording of
a step was inexact; all are corrected here. Corollary~\ref{cor:boxplanar} was read by that referee but not checked
against \cite{BB}.

This paper was then typeset from the two write-ups by further AI systems, with the notation unified. In the course of
this, Lemmas~\ref{lem:boxself} to~\ref{lem:transfer} of Section~\ref{sec:setting} were written anew; Axiom~\AxP\ was
removed from the hypotheses of Lemma~\ref{lem:factor} and Theorems~\ref{thm:clock} and~\ref{thm:directed}, whose proofs
did not use it beyond a positivity statement that Lemma~\ref{lem:threechain} supplies; and the proof of item~(6) of
Theorem~\ref{thm:clock} was replaced.

The assembled paper was then given to one more AI referee, with the text of \cite{BB} and nothing else. Before reading
the proofs it tested the statements of Sections~\ref{sec:setting} and~\ref{sec:structure} on the minimal spaces, on an
expansion of the square, on pull-backs and on spaces whose whole is unlike its intervals: by hand, by exact computation of
the chain probabilities up to $400$ points, and by simulation. It then re-derived the proofs of
Sections~\ref{sec:setting} to~\ref{sec:smooth} and compared Section~\ref{sec:boxspaces} with \cite{BB}. It found no
false statement and no wrong step in these sections. It found that two sentences of the abstract had lost hypotheses,
and that the statement on the dimension of planar box-spaces in the sense of \cite{BB} was not proved in the body; it
supplied the proof, which is now Corollary~\ref{cor:bbdim}. These and twelve smaller points are corrected in this
version. Corollary~\ref{cor:bbdim} and the other passages changed in response were checked by one AI system and have
not been refereed again.

What is quoted and not re-proved: Theorem~1.4 and Corollary~1.6 of \cite{Vignali}, a preprint that has not been
refereed and whose author reports a check in Lean, which we did not rerun; Lemmas~5.3 and~6.7 and Theorem~7.1 of \cite{Janson},
which were compared with the text of the arXiv version; the Borel isomorphism theorem \cite{Kechris}; and two
differentiation theorems \cite{Rudin}. The statements about \cite{BB} rest on a reading of the whole paper. The
statements about \cite{Kaneko} and \cite{Vignali} rest on a reading of both; those about \cite{AJ,DJ} rest on abstracts.

The numerical tests of Section~\ref{sec:open} are tests and not proofs. The programs are in the ancillary files with
their outputs. They were run twice, the second time with a different random seed for the first program, with the same
verdicts.
% ---- end sec-status.tex ----
% ---- begin refs.tex ----

% ---- end refs.tex ----

\end{document}